\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Hadwiger's (1957) Illumination Conjecture Holds for Polytopes Where No Direction Illuminates Three Vertices},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\I}{\mathcal I}
\newcommand{\ind}{\mathbf 1}
\newcommand{\intr}{\operatorname{int}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\card}{\#}

\title[Illumination when no direction illuminates three points]{Hadwiger's (1957) Illumination Conjecture Holds for Polytopes Where No Direction Illuminates Three Vertices}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25705722}{December 28, 2026, 08:15 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/HSTXB.FHPCG}{mathpreprints.org/HSTXB.FHPCG}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Hadwiger's illumination conjecture says that the boundary of every convex body in $\mathbb{R}^d$ can be illuminated by at most $2^d$ directions, and that $2^d$ directions are necessary only for parallelotopes. We prove this for every polytope in which no direction illuminates three vertices. More generally, let $X$ be a set of boundary points of a convex body $K$ such that no direction illuminates three points of $X$. We prove that the minimum number of directions illuminating $X$ is at most the volume of $K+X$ divided by the volume of $K$. This ratio is at most $2^d$, and $2^d$ directions are necessary precisely when $K$ is a parallelotope and $X$ contains every vertex of $K$. The minimum number of directions is also at most the least mass of a measure that majorizes all translates, by points of $X$, of any one probability measure on the interior of $K$. If $X$ consists of extreme points and some direction illuminates two of them, then this mass exceeds the minimum number of directions by a positive constant that does not depend on the probability measure. For products we characterize the finite sets $S$ of boundary points such that, for every set $X$ as above, each subset of $X\times S$ contains a subset with the same illumination number in which no direction illuminates three points. In dimension $d\ge3$ we also prove that every convex body that contains $2^d-1$ pairwise antipodal points and is not a parallelotope has illumination number exactly $2^d-1$, with no restriction on its other extreme points. Together with the volume bound this shows that $2^d-1$ directions illuminate any $2^d+2$ boundary points of a convex body in dimension $d\ge3$ that is not a parallelotope.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/HSTXB.FHPCG}{mathpreprints.org/HSTXB.FHPCG} and \href{https://github.com/david44hello/paper_hadwiger_illumination_no_triple/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-28, 08:17 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25705722}{doi:10.5281/zenodo.25705722} (latest \href{https://doi.org/10.5281/zenodo.25705721}{25705721}) \textperiodcentered{} \href{https://github.com/david44hello/paper_hadwiger_illumination_no_triple/tree/v1}{GitHub v1}
\item \textbf{2026-12-28, 18:35 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25725662}{doi:10.5281/zenodo.25725662} \textperiodcentered{} \href{https://github.com/david44hello/paper_hadwiger_illumination_no_triple/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_hadwiger_illumination_no_triple/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:intro}

Let $K$ be a convex body in $\R^d$, $d\ge1$, that is, a compact convex set
with nonempty interior. A nonzero vector $u$ \emph{illuminates} a boundary
point $x\in\partial K$ when $x+su\in\intr K$ for some $s>0$. All sufficiently
small positive steps then work. We also call such a vector a \emph{light}
and say that it \emph{serves} $x$. The \emph{illumination number} $\I(K)$
is the minimum number of lights that together serve the whole boundary.

A \emph{parallelotope} is an invertible affine image of the cube $[0,1]^d$.
Its illumination number is $2^d$. The illumination conjecture says that
$\I(K)\le2^d$ for every convex body, and that equality holds only for
parallelotopes. Hadwiger \cite{H} asked the question in 1957 for coverings by
translates of the interior, Gohberg and Markus \cite{GM} stated the conjecture for
coverings by smaller homothetic copies, and Boltyanski \cite{Bo} proved that
the least number of such copies is $\I(K)$. Levi \cite{L} had settled the
plane. In dimension three the bound of eight is due to Aiger, Har-Peled and
\v{Z}u\v{z}i\'c \cite{AHZ}. In every dimension Gorodzha \cite{Go} proves the
sharp bound $2^d$, with its equality case, for fractional illumination, and Korsky \cite{Ko}
proves $\I(K)\le Cd\,2^d$ with an absolute constant $C$.

\subsection*{Sets without an illuminated triple}
Write $m(X)$ for the minimum number of lights needed to serve all points of a
set $X\subseteq\partial K$, so that $m(\partial K)=\I(K)$, and set
\[
 V(X)=\frac{\vol(K+X)}{\vol K},\qquad K+X=\bigcup_{x\in X}(K+x)
\]
for finite $X$. Both quantities vanish for the empty set.
Every boundary point has a relatively open neighborhood served by
one light, so compactness provides a finite cover of the boundary.
Consequently any set on which no direction illuminates three points
is finite.

\begin{theorem}\label{main}
Let $K$ be a convex body in $\R^d$, and let $X\subseteq\partial K$ be a set
such that no direction illuminates three distinct points of $X$. Then
\[
 m(X)\le V(X)\le 2^d.
\]
If $X$ consists of extreme points of $K$, equality in the first
inequality holds precisely when no direction illuminates two points of $X$.
In general, $m(X)=2^d$ holds precisely when $K$ is a parallelotope and
$X$ contains every vertex of $K$.
\end{theorem}

A light serving a vertex of a polytope also serves every boundary point with positive
coefficient on that vertex in a convex combination of the vertices, by convexity.
Thus $\I(K)=m(X)$ if $K$ is a polytope with vertex set $X$, and
Theorem~\ref{main} settles the conjecture for the following polytopes.

\begin{corollary}\label{cor:polytopes}
Let $K$ be a $d$-dimensional convex polytope such that no direction illuminates three
of its vertices. Then $\I(K)\le2^d$, with equality precisely when $K$ is a
parallelotope.
\end{corollary}

We assume no bound on the number of vertices, but the hypothesis implies one. Each light serves at most two
points of $X$, so $\#X\le2m(X)\le2^{d+1}$ in Theorem~\ref{main}. The equality statement in
Theorem~\ref{main} allows $X$ to contain further points. For example, all four
vertices of a square and one edge midpoint satisfy the hypothesis on triples.
The midpoint can share a light with a vertex even though the light count is four.

\subsection*{One point short of the antipodal maximum}
Two points of $K$ are \emph{antipodal in $K$} if some linear functional
that is not constant on $K$ attains its minimum over $K$ at one of them and its
maximum at the other. In other words, they lie on distinct parallel
supporting hyperplanes of $K$. Such points cannot share a light. Danzer and Gr\"unbaum
\cite[Satz II]{DG} proved that at most $2^d$ points are pairwise antipodal in $K$,
and characterized equality. Our second theorem treats the next size.

\begin{theorem}\label{antipodal}
Let $d\ge3$. If a convex body $K\subset\R^d$ contains $2^d-1$ points
pairwise antipodal in $K$, then
\[
  \I(K)=
  \begin{cases}
       2^d & \text{if $K$ is a parallelotope},\\
       2^d-1 & \text{otherwise}.
  \end{cases}
\]
\end{theorem}

We allow $K$ to extend beyond the convex hull of the given $2^d-1$ points,
without any hypothesis on its remaining boundary or on the number of its
extreme points. For example, if $d\ge3$, a cube
with one vertex cut off, retaining all other vertices, has illumination
number exactly $2^d-1$. The two theorems together give a bound for arbitrary
sets of at most $2^d+2$ boundary points, without the restriction on triples.

\begin{corollary}\label{extra}
Let $d\ge3$, and let $K\subset\R^d$ be a convex body that is not a parallelotope.
Every set of at most $2^d+2$ boundary points of $K$ can be illuminated by at most $2^d-1$
directions.
\end{corollary}

We do not settle the illumination conjecture in general. We also do not know
whether $m(X)\le V(X)$ holds for every finite set of boundary points of every convex body. This would
give the bound $2^d$ for all polytopes. Proposition~\ref{simplex} proves the inequality for all finite sets
of points of a simplex.

\subsection*{The proofs}
For Theorem~\ref{main} we choose $t$ in the interior of $K$ at random and use the
directions $t-x$ for a random selection of points $x\in X$. We count every
unlit point and bound the number of coincident images. A random choice of one
reference point per pair compensates for directed cycles that can
arise in this count. This gives a lower bound for the volume ratio $V$ of each set
with an odd number of points (Sections~\ref{sec:count}--\ref{sec:odd}), and the Tutte--Berge
formula for matchings combines these bounds (Section~\ref{sec:lights}).
The equality case needs a rigidity statement. A polytope $P$ with
vertex set $Y$ is called \emph{vertex generated} if $P+Y=2P$.
Artstein-Avidan, Falah and Slomka \cite[Lemmas 2.1--2.2]{V} prove that such a polytope
is a parallelotope if $\#Y=2^d$, and that its faces are vertex generated.
The following test requires only one vertex whose translate has interior disjoint from
the others. We prove it in Section~\ref{sec:body}.

\begin{theorem}\label{isolated}
Let $P$ be a full-dimensional vertex-generated polytope. If one
vertex admits no common light with any other vertex, then $P$ is a
parallelotope.
\end{theorem}

For Theorem~\ref{antipodal} we compare volumes of translates indexed by one unlit
point for each input $t$ (Section~\ref{sec:increment}). If the claimed upper bound failed, equality in
an estimate for caps would force $K$ to be a polytope and determine how many of the $2^d-1$ points lie
on each face that has a vertex outside this set (Section~\ref{sec:caps}). Following how the unlit
vertex changes with $t$, we then reduce the problem to a cube whose missing corners are pairwise
nonadjacent (Sections~\ref{sec:coords} and~\ref{sec:finish}).
Corollary~\ref{extra} is proved in Section~\ref{sec:extra}.

\subsection*{Every probability measure in place of volume}
Volume plays no special role in the inequality $m(X)\le V(X)$. Let $\mu$ be a Borel probability measure
with $\mu(\intr K)=1$. It may have atoms. Write $\mu_x$ for the translate of $\mu$ by $x$, that is, the law of $t+x$ for $t$ of law $\mu$.
For a finite set $Y$ let $V_\mu(Y)$ be the least mass of a measure that majorizes $\mu_x$ for every $x\in Y$, in the order on measures.
Equivalently, $V_\mu(Y)$ is the integral of the maximum of the densities of these translates relative to their sum. The least majorizing measure itself is called the \emph{envelope} of the translates. We put $V_\mu(\varnothing)=0$.
For normalized volume on $K$ this is $V(Y)$. For the uniform measure on a finite nonempty set $F\subset\intr K$ it is $\#(F+Y)/\#F$.

\begin{theorem}\label{measure}
Let $X\subseteq\partial K$ be a set such that no direction illuminates three distinct points of $X$, and let $\mu$ be a
Borel probability measure with $\mu(\intr K)=1$. Then
\[
 m(X)\le V_\mu(X).
\]
If $X$ consists of extreme points of $K$ and some direction illuminates two points of $X$, there is a constant
$\delta(K,X)>0$, independent of $\mu$, such that
\[
 V_\mu(X)\ge m(X)+\delta(K,X)\qquad\text{for every such }\mu.
\]
If no direction illuminates two points of $X$, then $V_\mu(X)=m(X)=\#X$.
\end{theorem}

We first prove both inequalities for finite sets, in the form $\#(F+X)\ge(m(X)+\delta)\#F$ for every finite $F\subset\intr K$, and then pass to
arbitrary measures (Sections~\ref{sec:pass}--\ref{sec:gap}). For product measures the gap survives in products of convex bodies, under hypotheses on random matchings
and on the densities (Section~\ref{sec:gapproducts}).

\subsection*{Deleting points in products}
In a product of convex bodies three points can share a light although no three do in the factors. We ask when one can delete
points from a target set, without lowering the number of lights that it needs, until no light serves three of the remaining points. Call a
finite set of boundary points \emph{lit} if one light serves all of its points. For a finite set $S$ of boundary points
of a convex body and $s\in S$ write $J(s)$ for the collection of all
inclusion-maximal lit subsets of $S$ containing $s$. Call the family
of these collections \emph{laminar} if any two are disjoint or one
contains the other. A finite set $Y$ of boundary points admits a \emph{reduction} if there is
$R\subseteq Y$ with $m(R)=m(Y)$ and no lit triple in $R$. The \emph{compatibility graph} of a target set joins two of its points when some light serves both. Such points are called \emph{compatible}.

\begin{theorem}\label{N-class}
For a fixed finite set $S$ of boundary points of a convex body the following are equivalent.
\begin{enumerate}
\item The collections $J(s)$ are laminar.
\item For every convex body and every finite set $X$ of its boundary points with no lit triple,
every $Y\subseteq X\times S$ admits a reduction in the product body.
\item The same test holds for a single fixed six-point $X$ described
in Section~\ref{N-examples}, consisting of extreme points with no lit triple.
\end{enumerate}
One may instead use a fixed eight-point $X$ whose compatibility
graph has no triangle. If $S$ has no lit triple, the criterion is
that its compatibility graph is a disjoint union of stars and isolated
vertices.
\end{theorem}

A set that admits a reduction inherits the bound of Theorem~\ref{measure}. In the next statement $\conv Y$ is the convex hull, and
the measure may be any probability measure on the interior of the whole product, also with dependent coordinates.

\begin{theorem}\label{N-comparison}
Let $Y$ be a finite set of boundary points of a convex body $B$, and let $\mu$ be a Borel probability measure with $\mu(\intr B)=1$. Consider the comparison
\begin{equation}\label{N-comp}
 V_\mu(Y)\ge m(Y),\qquad
 V_\mu(Y)\ge m(Y)+\delta_Y
 \quad\text{if two vertices of $\conv Y$ are compatible},
\end{equation}
where $\delta_Y>0$ may depend on the body and $Y$ but is independent
of $\mu$. It holds whenever $Y$ admits a reduction. In particular it holds in the product body for every $Y\subseteq X\times S$ if
$X$ and $S$ are finite sets of boundary points of convex bodies, $X$ has no lit triple, and the collections $J(s)$, $s\in S$, are laminar. If $X$ has no lit triple and
the compatibility graph of $S$ is the four-vertex path, it also holds in the product body for every
$Y\subseteq X\times S$ with $m(Y)\le4$ or $\#Y\le8$.
\end{theorem}

Deletion can fail already for seven points of such a product with a four-vertex path (Theorem~\ref{N-sharp}), so the last part goes beyond reductions. It
rests on an increment for $V_\mu$ (Theorem~\ref{N-inc}). These results are proved in Section~\ref{sec:deletion}. We
make no general claim for products.

\subsection*{Earlier work}
Schejter \cite[Theorem 1]{S} proves the bound of Corollary~\ref{extra}
up to $2^d+1$ points. Lemma 3 there shows that the union of three translates of $K$
has more than twice the volume of $K$ if their centers are affinely independent
and no translate of the three centers lies in the interior of $K$.
We use Schejter's pairing viewpoint, and this comparison of volumes motivated our count of unlit points.
The last step in the proof of Theorem~\ref{antipodal}
uses the independent-corner construction in the proof of Theorem 6 there. We give the details, including the case
where a retained corner has no retained neighbor. Badalov \cite[Section 4]{B}
uses a graph of pairs of vertices with a common light for three-dimensional
polytopes with nine vertices. Tolmachev \cite{T} studies a different question, the
number of pairs of opposite lights for centrally symmetric bodies near the cube.

Two further papers of ours treat related questions. In \cite{PB} we prove $m(X)\le V(X)$ for every finite set of points of a product of ellipsoids. In
\cite{PH} we study random matchings of at most eight points without an illuminated triple in which each pair is matched with probability equal to the
common mass of the two translates of $\mu$. For one such matching the expected number of matched pairs and unmatched points that meet $Y$ is at most $V_\mu(Y)$, for all subsets $Y$ at
once. The same is proved there for any number of points with at most one pair $x,y$ such that $2(x-y)\in\intr K-\intr K$.
Section~\ref{sec:gapproducts} uses such matchings.

During the preparation and submission of this manuscript, we learned that Elias Badalov \cite{B} and Senlin Wu \cite{W} had also proved the three-dimensional case of Theorem~\ref{antipodal}. Our theorem holds in every dimension from three on, and this paper also proves the illumination conjecture for all polytopes in which no direction illuminates three vertices. Badalov treats three-dimensional bodies with seven pairwise antipodal points. Wu proves the upper bound of seven directions in dimension three already for five pairwise antipodal points, which goes farther than our theorem in that dimension. Our proof does not use their theorems. Its last step uses the construction of Schejter mentioned above, which extends a cap argument of Wu \cite[Proposition 7.1]{W}.

\section{Counting images of unlit points}\label{sec:count}

Call two boundary points compatible if they admit a common light.
The set $C_x$ of vectors illuminating $x$ is an open convex cone,
the union of the positive dilates of $\intr K-x$. Two points $x_i,x_j$
are compatible exactly when $x_j-x_i\in\intr K-\intr K$, since we may
shorten both steps to the same length. This is also the criterion
that the interiors of $K+x_i,K+x_j$ intersect. In the other case
the points are antipodal in $K$, meaning that some nonconstant
linear functional attains its maximum and minimum on $K$ at them.
Indeed separating the open translates forces their displacement to
span the entire width in a separating direction. The converse follows
using the same functional.

Suppose throughout Sections~\ref{sec:count}--\ref{sec:lights} that $X=\{x_1,\ldots,x_n\}$ has no
jointly illuminated triple. We identify subsets of indices with the
corresponding targets when taking sums or volumes. For $t\in\intr K$
define two partial maps on the indices. Write $L(i)=j$ if $j\ne i$
and $t-x_i$ illuminates $x_j$. Write $D(i)=j$ if $j\ne i$ and
\[
 t+x_j-x_i\in\intr K.
\]
The first is single valued because $t-x_i$ already illuminates $x_i$,
and $D$ is a restriction of $L$. All tests are measurable. We use
arrows for these maps, with the map specified when needed.

There are no directed triangles in $D$. Indeed, for the cycle
$i\to j\to k\to i$ put $b=(x_i+x_j+x_k)/3$. Then
\[
 t+x_i-b=\tfrac23(t+x_i-x_k)+\tfrac13(t+x_k-x_j)
\]
would be interior, as would its cyclic counterparts. This gives
a common light. Moreover any reciprocal pair in $D$ must be
\emph{short}, meaning $2(x_j-x_i)\in\intr K-\intr K$.
The short pairs form a matching. If $2(x_j-x_i)=p'-p$ and
$2(x_k-x_i)=q'-q$ with all four points interior, translating $x_i$
to $(p+q)/2$ also sends $x_j,x_k$ to interior points.

For an index set $A$ write $e(A)$ for the number of $D$-arrows
with both ends in $A$. Use uniform volume on $K$ for the expectation
in $t$. Each ordered arrow $i\to j$ in $D$ has probability
$\vol((K+x_i)\cap(K+x_j))/\vol K$. Hence
\begin{equation}\label{pair}
 2V(Q)\ge 2\#Q-\E_t e(Q)
\end{equation}
by the first two terms of inclusion-exclusion, for any fixed $Q$.

Let $R$ be the complement of $Q$ and put $U=R\setminus L(Q)$,
ignoring undefined images. Thus $U$ is the set missed by the
directions $t-x_i$ for $i\in Q$. For every $a\in U$ count the image
$y=t+x_a$. Such an image lies outside $\intr K+Q$, by the test for
$D$. If two counted images agree,
\[
 t+x_a=t'+x_b,\qquad a\in U(t),\quad b\in U(t'),
\]
then $a,b$ both belong to $U(t)$ and to $U(t')$. Indeed, if
$t-x_i$ illuminated $x_b$ for $i\in Q$, so would
$t'-x_i=t-x_i+x_a-x_b$. To see this, combine the interior point
$x_b+s(t-x_i)$ with $x_a$ in proportions $1:s$. Now interchange
the two representations.

Consequently, if $h_a$ is the indegree of $a$ in $D$ restricted to
$U(t)$, the multiplicity of the counted image is at most $1+h_a$.
Every other representation requires $t'=t+x_a-x_b\in\intr K$
and hence $D(b)=a$. Integrate on each domain of the translation
$t\mapsto t+x_a$, dividing by the actual image multiplicity.
The boundaries of the finitely many translates are null. We get
\begin{equation}\label{unlit}
 2(V(X)-V(Q))\ge \E_t\sum_{a\in U}\frac{2}{1+h_a}
 \ge \E_t(2\#U-e(U)),
\end{equation}
since $2/(1+h)\ge 2-h$ for integers $h\ge0$.
In particular the first inequality is strict if a positive-volume
part of $(K+X)\setminus(K+Q)$ receives no counted image.

For $n=2m+1$, partition the indices into $m$ pairs and a singleton
$z$, extending the short matching, so that $z$ belongs to no short pair. Choose one index from each pair
for $Q$. Then $\#U\ge1$, and \eqref{pair} and \eqref{unlit} give
\begin{equation}\label{gain}
 2V(X)-n\ge\E_t F,\qquad
 F=(\#U-1-e(Q))+(\#U-e(U)).
\end{equation}
Both brackets are nonnegative integers. Each $D$-arrow within $Q$
uses up one of the $m$ opportunities to illuminate a point of $R$.
The second bracket counts the vertices of $U$ without an outgoing
$D$-arrow into $U$. It is positive if $D$ restricted to $U$ is acyclic.
The next lemma allows for longer cycles.

\section{Averaging over the pairs}\label{sec:average}
\begin{lemma}\label{comb}
Fix $t$ and the partition above, and let $F$ be as in \eqref{gain}. Choose $Q$ independently and
uniformly within each pair. Then $\E_Q F\ge1$. The inequality is
strict if $L(i)$ is undefined for some paired index $i$.
\end{lemma}

\begin{proof}
For a vertex $v$ let $B_v$ count the $L$-arrows from $Q$ to $v$.
On $R$ define
\[
 g_v=(B_v-1)_+ + \ind_{\{B_v=0\}}\ind_{\{D(v)\notin U\}},
\]
where an undefined value counts as outside $U$. Put $g_v=0$ on $Q$.
Then $F$ is the sum of the $g_v$ and the following additional
contributions, each of value one, from $v\in Q$:
\begin{itemize}
\item $L(v)$ is undefined, or
\item $L(v)\in Q$ but $D(v)$ is undefined.
\end{itemize}
Indeed the first bracket in \eqref{gain} is $m-e(Q)$ minus the
number of distinct destinations in $R$ from $Q$ under $L$.
The second bracket counts the indicator terms.

If $F$ never vanishes, the bound follows by integrality. In this
case, if $L(i)$ is undefined for a paired $i$, we can choose a
$Q$ containing $i$ and meeting every directed cycle of $D$.
Reciprocal pairs are automatically met. Longer cycles are disjoint
and each has length at least four. Any $s\ge1$ of them together use
at least $4s$ vertices, of which at most three are unavailable
because of $z$ and the pair of $i$. They therefore meet at least
$\lceil(4s-3)/2\rceil\ge s$ available pairs. By Hall's marriage
theorem we can select a vertex of each such cycle in a distinct
available pair. Complete the choice arbitrarily. The nonempty
set $U$ is acyclic, so $F\ge2$ including the contribution at $i$.
This proves strictness in this case.

Now suppose some choice gives $F=0$. Fix one such choice for
structural information only. For it, every member of $U$ sends a
$D$-arrow into $U$. There is a directed cycle $C$ in $U$ of length
at least four, since the partition separates reciprocal pairs and
$D$ has no directed triangles.

Set aside all pairs whose members send $L$-arrows to each other.
Neither member of such a pair can ever belong to $U$. Let $P$ be
the set of vertices in the $p$ remaining pairs. At least three
of these pairs meet $C$, since at most one member of each lies in
$U$, and $z$ accounts for at most one further vertex.
For $v\in P\cup\{z\}$ let $d_v$ count its $L$-predecessors in $P$.
The vertex $z$ is never selected. For $v\in P$ let $a_v,b_v$
be the indicators that its mate sends an $L$-arrow to $v$ and
that $v$ sends one to its mate, respectively. Thus $a_v+b_v\le1$.
Let $H$ count the $L$-arrows from $P$ to the pairs set aside and
$J$ the vertices in $P$ with undefined $L$.
Counting arrows gives
\begin{equation}\label{sum}
 \sum_{v\in P}(2-d_v-a_v+b_v)=2p+d_z+H+J .
\end{equation}

We bound $8\E_Q F$ from below in units corresponding to probability
$1/8$. For $v\in P$ compare $8\E_Q g_v$ with the summand
$2-d_v-a_v+b_v$ in \eqref{sum}. The expectation is still over the original independent
choices. The fixed choice with $F=0$ enters only through the structure described above.
\begin{enumerate}
\item If $a_v=1$ the summand is $1-d_v\le0$.
\item If $d_v=0$, then $v\in U$ whenever $v\in R$.
If $D(v)$ is undefined, its mate, or in a pair set aside, this
gives four units, enough even for $b_v=1$. If $D(v)$ belongs to
another pair in $P$, the event $v\in R$, $D(v)\in Q$ gives two units
and $b_v=0$. Allow a loss of two units if $D(v)=z$.
\item If $d_v=1$ and $a_v=0$, write $u$ for the unique predecessor
in $P$. When $u,v\in R$, an event of probability $1/4$, we have
$v\in U$. This gives two units if $D(v)$ is undefined, its mate,
or in a pair set aside. For $D(v)\in P$ different from its mate
and from $u$, the conditional probability that $D(v)\in Q$ is at
least $1/2$, giving the one unit required. Allow a loss of one unit
if $D(v)=z$. Finally if $D(v)=u$, then $D(u)$ must be undefined,
since $L(u)=v$ and $u,v$ are in different pairs. The additional
contribution at $u$ when both lie in $Q$ supplies two units, of
which we use one. Here $L(u)=v$ is defined and lies in $P$, so this
contribution is separate from those of $H$ and $J$ below. Different $v$ here use distinct $u$.
\item For $d_v\ge2$ and $a_v=0$ the only positive summand occurs
at $d_v=2$, $b_v=1$. If the two predecessors are in distinct
pairs, both lie in $Q$ with $v\in R$ with probability $1/8$.
This gives one unit from $(B_v-1)_+$. Otherwise allow a loss of
one unit and call $v$ exceptional.
\end{enumerate}

If there are $N$ exceptional vertices then $2N\le p-3$. Indeed
each uses a pair with one internal $L$-arrow and another pair with
both $L$-arrows into $v$. These $2N$ pairs are distinct, since the
two roles are disjoint and each role determines $v$. None meets
$C$. The vertex $v$ itself cannot be on $C$, since it points to
its mate under $L$ and the two cannot both be on $C$. If its mate
were on $C$, then $v$ would be selected in the zero choice and its
mate would be hit. A member of the second pair on $C$ would force
$v$ onto $C$.

The losses from arrows to $z$ are covered by $d_z+8\E_Q g_z$.
For $d_z=0$ there is no loss. If $d_z=1$ and $D(u)=z$ for the sole
predecessor $u\in P$, then $D(z)\ne u$ by the separation of
reciprocal pairs. When $u\in R$, $z\in U$ and its $D$-destination
is outside $U$ with conditional probability at least $1/2$, giving
at least two units. If $d_z=2$ and the predecessors are paired
together then $z$ is always hit and the allowances at arrows to $z$
are unnecessary. If they belong to different pairs, the probability
that both are selected is $1/4$, giving two units from duplication.
For $d_z\ge3$ we have
$8\E_Q g_z\ge8\E_Q(B_z-1)=4d_z-8\ge d_z$.
The losses are at most $2d_z$.

Each of the $J$ undefined values in $P$ gives a further four units
by selection. Each of the $H$ arrows gives a further two units
when its source is selected and its destination is in $R$. That
destination already receives its mate's arrow, so all such additional
hits count separately. Thus
\[
 8\E_Q F\ge 2p+3H+5J-N .
\]
For $p\ge4$ this is at least eight by $2N\le p-3$ and integrality.
For $p=3$ the zero choice has $\#U=4$ and $e(Q)=3$.
A selected label outside $P$ can send an $L$-arrow only to its mate, which lies outside $Q$.
The three selected members of $P$ must all send $D$-arrows into $Q$.
They cannot all send among themselves since this would give a
directed cycle of length two or three in $Q$. Thus $H\ge1$.
These estimates are strict whenever $J\ge1$, completing the proof.
\end{proof}

\section{Strictness on odd sets}\label{sec:odd}
\begin{lemma}\label{odd}
If $\#X=n=2m+1$, then $V(X)\ge m+1$. If $n\ge3$ and all members
of $X$ are extreme points of $K$, then $V(X)>m+1$.
\end{lemma}
\begin{proof}
Average \eqref{gain} over $Q$ and apply Lemma~\ref{comb}.
Suppose there is equality, $n\ge3$, and all targets are extreme.
Fix the pairing and $z$ as before. Then $\E_Q F=1$ for almost every
$t$, and \eqref{unlit} must be sharp for every choice of $Q$, since
all these choices have positive probability. By Lemma~\ref{comb},
for almost every $t$ each paired $i$ has a second lit label $L(i)$.

We claim that $x_z$ is compatible with every paired target. Fix
a paired $i$, with mate $i'$. Choose a linear functional $\ell$
strictly maximized at $x_i$ among the targets and taking distinct
values on them. This is possible by separating $x_i$ from the convex
hull of the remaining finite set and perturbing. The point $x_i$ need not be exposed in $K$. Restrict $t$ to
the open part of $\intr K$ where $\ell(t)-\min_K\ell$ is less than
the smallest positive gap between the target values. This set has
positive volume. Every $D$-arrow strictly increases the target
value of $\ell$. In particular $D(i)$ is undefined and $D$ is
acyclic. For almost every such $t$ the second bracket of
\eqref{gain} is at least one for every choice of $Q$, so its first
bracket vanishes for every choice.

Write $v=L(i)$. If $v$ were in another pair, selecting $i,v$ together
would give an additional contribution in the proof of
Lemma~\ref{comb}, contrary to the vanishing first bracket.
Thus $v\in\{i',z\}$. For almost every such $t$ some $j$, which may depend on $t$,
must satisfy $D(j)=v$. Otherwise $y=t+x_v$ lies in no other translate,
apart from null boundaries, and it is omitted by the count in
\eqref{unlit} for any $Q$ containing $i$. Indeed $v$ is then outside
$Q$ but lit, and any other interior representation requires an
incoming arrow. If the omission occurred on a positive-volume set,
we could fix $v$ on a positive-volume subset and translate it by
$x_v$, contradicting sharpness.

If $j$ belonged to any other pair we could select $i,j$ together.
Both $L$-arrows would then hit $v\in R$, a duplication in the
first bracket. Hence $j=z$ when $v=i'$, and $j=i'$ when $v=z$.
Either way $x_z$ is compatible with $x_{i'}$. Varying $i$
proves the claim.

Now fix a paired $i$. In $\intr K$ let
$O_j=\{t:t-x_i\in C_{x_j}\}$ for $j\ne i$.
The open set $O_z$ is nonempty. Its relative closure is disjoint
from that of every other $O_j$. Otherwise $t-x_i$ at a common
closure point would illuminate $x_i$ and belong to the closures
of both other cones. Adding a sufficiently small positive multiple
of a common light for $x_j,x_z$ gives a light for three targets.
Here an open convex cone contains the sum of an interior vector and
a vector of its closure, as follows by translating a small open ball
and approximating the latter vector.

The finitely many relative closures cover $\intr K$, since almost
every $t$ is in their union. By connectedness all $O_j$ other than
$O_z$ are empty. This holds for every paired $i$, so the $2m$
targets other than $x_z$ are mutually incompatible. Their translates
alone have volume ratio $2m\ge m+1$. Moreover $2x_z$ lies outside
all their closed translates by extremality. Its neighborhood in
$x_z+K$ contributes positive additional volume, a contradiction.
\end{proof}

\section{From odd sets to the light count}\label{sec:lights}

Consider the compatibility graph $G$ on $X$. Under the triple
hypothesis, $m(X)=n-\nu(G)$ where $\nu$ is the largest matching
size. Indeed a matching saves one light per edge, and assigning
each target to one of the lights serving it gives disjoint pairs
for every saving.

We recall the Tutte--Berge formula. Write $o(G-S)$ for the number
of odd components after deletion of $S$. Then
\[
 n-2\nu(G)=\max_S \big(o(G-S)-\#S\big).
\]
For completeness, any matching leaves at least the indicated
number uncovered. To prove attainability, induct on the number
of vertices, starting with the empty graph. Choose a maximizing
$S$ of largest size. There are no even components of $G-S$, since
moving any vertex of one into $S$ produces at least one odd component
in its place. In each odd component $B$, every nonempty
$A\subseteq B$ has $o(B-A)\le\#A-1$. Indeed moving $A$ to $S$
strictly decreases the expression, and parity gives the bound.
Now delete any one vertex $b$ from $B$. Taking $A$ to be $b$ together with an arbitrary further set $T$
gives $o((B\setminus\{b\})-T)\le\#T$, so $B$ without $b$ has a perfect matching by
induction. Every subset $W$ of $S$ is adjacent to at least $\#W$
distinct components, since otherwise returning $W$ to $G-S$
would increase the expression. Hall's theorem matches $S$ into
distinct components. Use one such edge for each member of $S$
and the indicated matchings inside components, leaving one arbitrary vertex uncovered in every component
that Hall's matching does not use. This attains the formula.

Let $S$ be as in this proof. Translates from different components
have disjoint interiors. Apply Lemma~\ref{odd} within each component,
discarding the translates of $S$. This gives
\[
 V(X)\ge\frac{n-\#S+o(G-S)}2=n-\nu(G)=m(X).
\]
If all targets are extreme, every discarded translate has positive
exclusive volume near twice its target. Thus equality requires $S$
empty and every component a singleton by Lemma~\ref{odd}.
Conversely pairwise incompatible points give equality immediately.

\section{The equality case for the body}\label{sec:body}

We prove Theorem~\ref{isolated} before finishing the argument.
Let $v$ be the specified vertex and $Y$ the vertex set of $P$.
For a facet $A$ missing $v$, let a linear functional $a$ expose it
with maximum $M$ and minimum $m$ on $P$.
Every point of $v+\operatorname{relint} A$ is interior to $2P$.
A supporting functional there would have to maximize on $P$ at
both $v$ and a relative interior point of $A$, which is impossible.

Approach such a point from outside $P+v$ within $2P$. Closedness,
finiteness and $P+Y=2P$ place it in some $P+x$ with $x\in Y$,
$x\ne v$. The interiors of $P+v,P+x$ are disjoint. A separating
hyperplane must be the facet plane of $v+A$, so
\[
 M+a(v)=m+a(x).
\]
This forces $a(v)=m$ and $a(x)=M$. The finitely many translates
of the minimizing face thus cover $v+\operatorname{relint} A$,
so that face is itself a facet, containing $v$.

Induct on dimension, starting with a segment. Every face through
$v$ inherits vertex generation by restricting a midpoint representation
to the face, as in \cite[Lemma 2.2]{V}. It inherits antipodality
of $v$ to every other vertex by restricting the separating functionals.
Hence every proper positive-dimensional face through $v$ is a
parallelotope. We show that $v$ is simple, that is, that it lies on exactly $d$ edges. This is automatic in
dimension two. In higher dimensions cut the edges from $v$ near
$v$ by a hyperplane to form the vertex figure $B$. Its facets are
simplices since they are vertex figures of the facets through $v$.

Take an edge $ve$ and a facet containing $e$ but missing $v$, which
exists since the facets through $e$ intersect only at $e$. Use the
functional above, now affinely normalized to $a(e)=1$, $a(v)=0$.
The opposite facet cuts out a simplex facet of $B$ at $a=0$.
Write $b_e$ for the intersection of $ve$ with $B$. Each neighbor
$b_f$ of $b_e$ comes from an edge $vf$ spanning a parallelogram
face with $ve$. Thus $e+f-v\in P$ and $a(f)=0$.
All neighbors of $b_e$ lie on the simplex facet. Consequently
$b_e$ uniquely maximizes $a$ on $B$ by the edge description of its
tangent cone. Any other vertex of positive value would admit a
strictly increasing edge path to $b_e$, impossible since the last
step would start at value zero. Thus $B$ is a pyramid over a simplex,
hence a simplex.

The $d$ incident facets at $v$ now give independent coordinate
lower bounds. Each remaining facet is parallel to one of these by
the opposite facet argument, and boundedness requires an upper bound
on each coordinate. This proves Theorem~\ref{isolated}.

\begin{proof}[Conclusion of Theorem~\ref{main}]
The inclusion $K+X\subseteq 2K$ gives the upper bound for $V(X)$.
If $m(X)=2^d$, equality of volumes and compactness imply $K+X=2K$.
For every extreme point $v$ of $K$, writing $2v=x+y$ with $x\in X$
and $y\in K$ forces $v=x=y$. Thus $K$ is a polytope and its
vertex set $Y$ is contained in $X$. For the latter implication one can
also note that $K$ and $\conv X$ have the same support function.
Illuminating $Y$ suffices for the boundary, so $m(Y)=2^d$ and
$V(Y)=2^d$. Hence $K+Y=2K$, and equality for extreme targets gives
pairwise incompatibility in $Y$. Theorem~\ref{isolated} yields a
parallelotope. Conversely its $2^d$ vertices are pairwise antipodal
and one direction per vertex suffices for the whole body.
\end{proof}

\section{An increment for unions of translates}\label{sec:increment}

Sections~\ref{sec:increment}--\ref{sec:finish} and~\ref{sec:simplex} are independent of Theorem~\ref{main},
and the letters $X$, $Q$ and $U$ now get new meanings.
From here on we write $|E|$ for the volume $\vol E$, and $A+B$ for Minkowski addition. The number of elements of a set is still $\#$. A zero
vector lights no boundary point. For compact $X\subset\partial K$,
a finite set $Q\subset\R^d$ and $t\in\R^d$, let $U(t)$ be the set
of $x\in X$ that none of the vectors $t-q$, $q\in Q$, illuminates.
\begin{lemma}\label{increment}
For every compact $T\subset\R^d$,
\[
 |(X+T)\setminus(Q+K)|\ \ge\ |\{t\in T:U(t)\ne\varnothing\}|.
\]
\end{lemma}
\begin{proof}
Let $A(x)$ be the nonempty compact set of unit outward normals
of supporting hyperplanes at $x$. A vector $v$ fails to illuminate
$x$ precisely if some $a\in A(x)$ has $a\cdot v\ge0$, by separation
of the ray from the open interior. The graph of $A$ is closed.
By compactness of the unit sphere the unlit relation is closed, and
its projection $E=\{t\in T:U(t)\ne\varnothing\}$ is compact.

First let $X$ be finite and fix any ordering. Send $t\in E$ to
$y=t+x$ for the first $x\in U(t)$. For each $q$ some $a\in A(x)$
has $a\cdot(t-q)\ge0$, so $y-q$ is outside $\intr K$.
If $t+x=t'+x'$ for two selected points then for every such witness
\[
 a\cdot(t'-q)=a\cdot(t-q)+a\cdot(x-x')\ge a\cdot(t-q).
\]
Thus $x$ is eligible at $t'$ as well, and conversely. Priority
gives $x=x'$ and $t=t'$. This injection is a translation on each
piece of a finite Borel partition. The boundaries of the finitely many
translates of $K$ have measure zero, proving the estimate.

For general nonempty $X$, choose $\varepsilon>0$ and a finite list
$x_i\in X$ such that each $A(x)$ is within Hausdorff distance
$\varepsilon/(1+M)$ of some $A(x_i)$, where
$M=\max(\{0\}\cup\{|t-q|:t\in T,q\in Q\})$ and vector bars denote
Euclidean length. Such a list exists by recording which sets in a
finite cover of the sphere by sets of sufficiently small diameter meet
each normal set. For $t\in E$ take the first $x_i$ for which every
$q$ has a witness in $A(x_i)$ with $a\cdot(t-q)\ge-\varepsilon$.
The list guarantees existence. The tests are closed and the same
inequality as above proves injectivity. Choose an inscribed ball of
radius $r>0$ about $c$ in $K$. For $0<2\varepsilon<r$, the images
avoid
\[
 Q+\big(c+(1-2\varepsilon/r)(K-c)\big),
\]
since in each witnessing normal direction the support of the shrunken
body is at least $2\varepsilon$ below that of $K$ while
$a\cdot(t+x_i-q)\ge h_K(a)-\varepsilon$, with $h_K$ the support
function. Letting $\varepsilon$ decrease to zero proves the claim
by continuity of volume and the same null boundary observation.
Empty sets cause no difficulty.
\end{proof}

\section{Caps and the resulting face counts}\label{sec:caps}
Throughout Sections~\ref{sec:caps}--\ref{sec:finish} assume that $N=2^d$, that $K$ is as in
Theorem~\ref{antipodal}, that $Q\subset K$ is the given set of $N-1$ points pairwise antipodal in $K$,
and that $\I(K)\ge N$. We call the points of $Q$ marked points, or marks.
With $X=\partial K$ the set $U(t)$ is always nonempty. By
Lemma~\ref{increment},
\begin{equation}\label{inc}
 |(K+T)\setminus(Q+K)|\ge |T|\qquad(T\subset K\text{ compact}).
\end{equation}
The $K+q$ have disjoint interiors by the parallel supports, so
$|2K\setminus(Q+K)|=|K|$.

Fix a nonzero functional $u$ and put $h=\max_K u$,
$C(s)=\{z\in K:u(z)>h-s\}$. Take $T=K\setminus C(s)$ in
\eqref{inc}. The cap $2C(s/2)$ is disjoint from $K+T$, so its part
outside $Q+K$ has volume at most $|C(s)|$. Counting the rest gives
\begin{equation}\label{cap}
 N |C(s/2)|\le |C(s)|+\sum_{q\in Q}|C(s-h+u(q))|\qquad(s>0).
\end{equation}

\begin{lemma}\label{poly}
Under the assumptions of this section, $K$ is a polytope.
\end{lemma}
\begin{proof}
Suppose $h>\max_Q u$ and take $s=h-\max_Q u$. Every cap in
the sum is empty. For each maximizer $z$ the half-size copy of $C(s)$
about $z$ lies in $C(s/2)$. By \eqref{cap} these sets have equal
volume, so their closures agree by convexity. Two different centers
would make the same bounded nonempty set invariant under a nonzero
translation. Hence $z$ is unique.

Every point at positive depth $h-u(x)<s/2$ can be doubled away
from $z$ until its depth belongs to $[s/2,s]$, staying in $K$ by
the closed cap equality. Thus $K$ is the convex hull of $z$ and the
compact set at depth at least $s/2$. This strict gap makes $z$ the
unique maximizer for every nearby functional as well.

The polytope $P=\conv Q$ is full dimensional. Indeed the translates
$P+q$ have disjoint relative interiors and lie in $2P$, giving
$N-1\le 2^{\dim P}$. For each $z$ obtained above, the cone
$\{w:w(z)>\max_Q w\}$ is convex and open. On it the maximizer on
$K$ is locally constant by the preceding argument, so equals $z$
throughout. Since $z$ violates some facet inequality of $P$, it is
the unique maximizer for one of finitely many facet normals.
Consequently only finitely many $z$ occur. Comparing support functions
now gives $K$ as the convex hull of these points and $Q$.
\end{proof}

Replace each $q$ by a vertex of its smallest face in $K$. This
preserves every supporting plane through the original point and
therefore all pairwise antipodal relations and distinctness. We
continue to write $Q$ for the new set and call its elements marked.
The argument for \eqref{cap} applies to the new $Q$.

\begin{lemma}\label{counts}
Every $j$-face $F$ containing an unmarked vertex has $2^j-1$ marks,
including $F=K$.
\end{lemma}
\begin{proof}
For a proper face take $u$ exposing $F$. As $s\downarrow0$,
$|C(s/2)|/|C(s)|\to 2^{j-d}$. Indeed triangulate the polytope
compatibly with its faces. A full simplex meeting $F$ in an $\ell$-face
contributes a positive constant times $s^{d-\ell}$ to leading order.
In barycentric coordinates scale the $d-\ell$ weights off that face
by $s$. The new weights range over a bounded simplex given by the
depth inequality, and the remaining simplex factor tends uniformly
to its full $\ell$-volume in barycentric coordinates. Some full
simplices meet $F$ in dimension $j$ and those missing $F$ do not
contribute for small $s$. Dividing \eqref{cap} by $|C(s)|$ gives
$\#(F\cap Q)\ge2^j-1$.
The translates $F+q$, $q\in F\cap Q$, have disjoint relative
interiors in $2F$, by restricting the separating functionals.
If there are $2^j$ such translates they fill $2F$ by equal volume
and closedness. Each vertex $x$ of $F$ then has $2x=q+z$ for some
mark $q$ and $z\in F$, forcing $x=q$. This proves the claim for
proper faces, and the count for $K$ is given.
\end{proof}

\section{Coordinates at an unmarked vertex}\label{sec:coords}

Choose an unmarked vertex $x$, which exists since otherwise one
light per vertex suffices. For each marked vertex $q$, let $F(q)$
be the smallest face containing $x$ and $q$.
\begin{lemma}\label{simple}
The vertex $x$ is simple, that is, it lies on exactly $d$ edges. Each positive-dimensional face through $x$
is $F(q)$ for exactly one mark $q$.
\end{lemma}
\begin{proof}
Induct on the dimension $k$ of a face $F$ through $x$. The assertion
for edges follows from Lemma~\ref{counts}. If $k\ge2$, the proper
positive-dimensional subfaces through $x$ already account for one
distinct mark each. They correspond to the nonempty proper faces of
the vertex figure of $F$ at $x$, of dimension $k-1$.

An $m$-polytope has at least $\binom{m+1}{r+1}$ faces of dimension
$r$, $0\le r\le m$. For $r<m$ count those in a facet and, separately,
those containing a vertex outside the facet. Induction in the facet
and the vertex figure gives $\binom m{r+1}+\binom m r$, counting the
vertex itself when $r=0$. For $m\ge2$ a nonsimplex has both an extra
vertex and an extra edge over the simplex counts, the latter by the
minimum degree $m$. A one-dimensional polytope is a simplex.
Thus the vertex figure in question has at least $2^k-2$ nonempty
proper faces, and at least $2^k$ if it is not a simplex. With
$2^k-1$ marks available it must be a simplex, leaving precisely one
mark with $F(q)=F$. Taking $F=K$ also proves simplicity.
\end{proof}

Use affine coordinates with $x=0$ and the neighbors of $x$ at the
coordinate unit vectors $e_i$. This is possible by simplicity.
The incident facets are on the coordinate planes and $K$ lies in
the nonnegative orthant. For each nonempty $S\subseteq\{1,\ldots,d\}$
there is one mark $q_S$ with positive coordinates precisely in $S$,
by applying Lemma~\ref{simple} to the face obtained by setting the
other coordinates to zero. In particular $q_{\{i\}}=e_i$.
Set $M_i=\max_{z\in K} z_i$.

\begin{lemma}\label{switch}
If $M_i>1$, then every $q_S$ with $i\in S$ and $\#S\ge2$ has
$i$-th coordinate $M_i$.
\end{lemma}
\begin{proof}
Take $X$ to be the vertex set, $T=K$. Every $U(t)$ is nonempty
because otherwise the vertices, hence the boundary, would be illuminated.
Every ordering in the finite proof of Lemma~\ref{increment} therefore
maps $K$ onto $2K\setminus(Q+K)$ up to null sets, by equality of
the volumes. For two vertices $v,w$ put them first in the order and
interchange them, leaving all others fixed. The two maps agree except
on the set $E$ where both are unlit. By injectivity $E+v$ and $E+w$
agree up to null sets. Boundedness forces $|E|=0$ if $v\ne w$,
by iterating the translation. Hence almost every $t$ has a unique
unlit vertex.

For $t\in\intr K$ sufficiently near $e_i$, the origin is unlit
exactly when $t_i\le1$. Indeed to light the origin one needs $t-q$
strictly positive in every coordinate, and only $q=e_i$ can work
there. Since $M_i>1$, the plane $t_i=1$ has a relatively open patch
inside $\intr K$ arbitrarily close to $e_i$. To see this take an
interior point on the plane by interpolation, then move toward $e_i$.

At vertex $v$ a vector $t-q$ fails to illuminate precisely when
$a\cdot(t-q)\ge0$ for some incident outward facet normal $a$.
Choose a point in the patch off all the finitely many test planes
which do not contain the patch. In a small ball about it, within the
interior, all tests are constant on each open side. On the lower side
the only unlit vertex is 0, and on the upper side a different vertex
$y$ is unlit. For some $q$ its light reaches $y$ on the lower side
and fails on the upper side. An incident facet normal at $y$ must
therefore be a positive multiple of $e_i$. So $z_i=M_i$ defines a
facet of $K$ containing $y$. The vertex $y$ is unmarked since
$t-q$ lights $q$ for interior $t$.

Both parallel facets $z_i=0$ and $z_i=M_i$ contain $2^{d-1}-1$
marks by Lemma~\ref{counts}. Only one mark is left between them,
and that is $e_i$.
\end{proof}

\begin{lemma}\label{corners}
For $\#S\ge2$ one has $(q_S)_i=M_i$ for all $i\in S$.
\end{lemma}
\begin{proof}
Induct on $\#S$. For $M_i>1$ use Lemma~\ref{switch}. Consider
$i\in S$ with $M_i=1$, where the conclusion holds also for
singletons. Put $R=S\setminus\{i\}$, assumed nonempty. Take a
linear functional $w$ of positive range attaining its maximum at $q_S$
and its minimum at $q_R$.

We claim $\sum_{j\in R}w_j(q_S)_j\le0$, strictly if any coefficient
in $R$ is nonzero. For $\#R=1$, compare $w(q_R)$ with $w(0)$.
If $\#R\ge3$, dropping any $j$ from $R$ leaves every other entry
unchanged by induction. Minimality against $q_{R\setminus\{j\}}$
gives $w_j\le0$. For $\#R=2$, the only case requiring care is
$R=\{j,k\}$ with $w_j>0$. By induction and comparison with $e_k$,
\[
 w_j M_j+w_k(M_k-1)\le0.
\]
Hence $M_k>1$ and $w_k<0$. The $k$-th coordinate of $q_S$ equals
$M_k$ by Lemma~\ref{switch}, so the contribution from $R$ is at
most $w_j M_j+w_kM_k\le w_k<0$. This proves the claim.

Since $w(q_S)\ge0$ and $w(q_S)>w(q_R)$, the claim forces $w_i>0$.
Comparison with $e_i$ gives $w_i\le w(q_S)\le w_i(q_S)_i$,
proving the assertion.
\end{proof}

\section{Finishing the illumination}\label{sec:finish}

Scale coordinate $i$ by $1/M_i$, and keep the name $K$. By Lemma~\ref{corners} the resulting
body lies in the unit cube and contains 0 and all binary vertices with
at least two ones. Thus the set $\mathcal M$ of missing cube corners is
independent in the cube graph. If $\mathcal M$ is empty we have the cube.

Suppose $\mathcal M$ is nonempty. We apply the cap construction in
\cite[proof of Theorem 6, pp.~6--7]{S}, with a single chosen
omission and without the extra lifting coordinate. Here are the
details. Let $P$ be the convex hull of the retained cube corners,
and write $L_v(z)=\sum_i|z_i-v_i|$ for $z$ in the cube.
The following description of $P$ is credited in
\cite[p.~7]{S} to Lee \cite{Lee} and also follows from \cite[Corollary 8]{AADK}:
\[
 P=[0,1]^d\cap\bigcap_{v\in\mathcal M}\{z:L_v(z)\ge1\}.
\]
Indeed $L_v$ is affine on the cube and the section $L_v=1$ is the
simplex on the neighbors of $v$. Its vertices are retained, so it
survives every other cut. Any new vertex would have to be a vertex
of such a simplex. The cube center is interior to $P$ since $d\ge3$.

Fix $b\in\mathcal M$. Use the inward cube diagonals at all corners except
$b$, with components of magnitude one, making the following change.
At each neighbor of $b$ reduce the magnitude in the coordinate in
which it differs from $b$ to $\eta$, where
\[
 0<\eta<\min\{1/2,\ \min_{z\in K}\|z-b\|_\infty\}.
\]
Such a choice exists by compactness. At every retained corner the
assigned direction enters the cube and strictly increases every
active $L_v$. Only one term decreases, at speed at most one, and at
least two increase, one at speed one. These lights therefore illuminate
the retained hull into its own interior. This includes a retained corner all of whose neighbors are missing.

Every point in $K\setminus P$ has $L_v<1$ for exactly one $v\in\mathcal M$
by the triangle inequality and independence. For $v\ne b$ use the
unmodified diagonal at $v$. For $v=b$ use the direction at its
neighbor along the largest deviation from $b$. In the latter case
only this deviation decreases, from a value greater than $\eta$,
at speed $\eta$. The time to reach $L_v=1$ is less than one in
both cases since the rate is $d$ or $d-1-\eta$. At that time all
deviations are positive, hence also less than one. No other cut can
be active there. Indeed equality would require distinct missing
corners at distance two, and equality in the triangle inequality
forces agreement with them on every coordinate they share, of
which there is at least one. A slightly longer step enters $\intr P$.
We have used $N-1$ lights, contradicting $\I(K)\ge N$. Hence $\I(K)\le N-1$ unless $K$ is a parallelotope.
At least $N-1$ lights are necessary, since no light serves two points of $Q$.
A parallelotope needs one light for each of its $N$ pairwise antipodal vertices, and these suffice.
This proves Theorem~\ref{antipodal}.

\section{Arbitrary sets of $2^d+2$ boundary points}\label{sec:extra}

\begin{proof}[Proof of Corollary~\ref{extra}]
Put $N=2^d$. We may enlarge the set to $N+2$ points.
If no triple shares a light, Theorem~\ref{main} applies. Otherwise
illuminate a triple by one direction. If any two of the remaining
$N-1$ points are compatible, the total required is at most
$1+1+(N-3)=N-1$. Otherwise these $N-1$ points are pairwise
antipodal in $K$. By Theorem~\ref{antipodal}, a body
with that many pairwise antipodal points admits $N-1$ lights for
its whole boundary unless it is a parallelotope.
\end{proof}

\section{A comparison for target sets on a simplex}\label{sec:simplex}

The increment in Lemma~\ref{increment} gives a volume of at least
$|K|$ when $T=K$ and $U(t)$ is never empty. Here is a case where one can sum disjoint contributions
all the way to the illumination number. For a finite nonempty
$X\subset K$, which may contain interior points, let $m_K(X)$ be the minimum number of nonzero
vectors illuminating $X$, with every such vector serving every
interior point.
\begin{proposition}\label{simplex}
Let $K$ be a simplex, and let $X\subset K$ be finite and nonempty. Then $m_K(X)|K|\le |K+X|$.
\end{proposition}
\begin{proof}
Use barycentric coordinates, identifying $K$ with the probability
vectors in $\R^{d+1}$, and use intrinsic volumes. Each light has
coordinate sum zero and at least one negative coordinate. If this
coordinate is $i$, the light reaches only points with $x_i>0$.
Conversely the vector with entry $-d$ at $i$ and 1 elsewhere
lights all such points. Thus $m=m_K(X)$ is the minimum number of
indices meeting the support of every target.

Order $X$. For $t\in\intr K\setminus X$ repeat the following $m$
times. Take the first $x$ whose support avoids all indices already
selected, output $t+x$, and select the first index maximizing
$x_i-t_i$. Such an $x$ exists by minimality of $m$ and the maximum
is positive. Every step is a translation on each piece of a finite
measurable partition.

Suppose steps $r\le s$ on inputs $t,t'$ have the same output
$y=t+x=t'+x'$. We show by induction that the same indices were
selected on both paths at all steps before $r$. The same earlier
indices force the same next target $q$. On the first path the
scores are $q-y+x$. Their winning index $i$ has $x_i=0$ since
$x$ survived. Therefore $i$ is the first maximizer of $q-y$:
all increments are nonnegative and its own is zero. The second
path gives the same first maximizer, proving the induction.

At step $r$ both paths now take $x$. If $r<s$, the index $k$
chosen then on the second path has $x'_k=0$. But
$x_k-t'_k=x'_k-t_k<0$, impossible for a winning score. Hence $r=s$,
$x=x'$ and $t=t'$. The $m$ copies have disjoint images in $K+X$.
\end{proof}

For arbitrary target sets on a simplex the same conclusion holds
with outer volume, by retaining one representative of each support.
We do not establish the comparison for arbitrary convex bodies.

\section{From finite sets to probability measures}\label{sec:pass}

The remaining sections prove Theorems~\ref{measure}, \ref{N-class} and~\ref{N-comparison}. In Sections~\ref{sec:pass}--\ref{sec:gap} $U$ denotes the interior of $K$, the set of
targets is called $S$, and its points are also called labels. We first compare the envelope of the translates of a measure with sumsets of finite sets.
In this section $V_\mu(S)$ is defined as in Section~\ref{sec:intro} for any finite $S\subset\R^d$ and any Borel probability measure $\mu$ on $\R^d$.

Let $S$ be finite and nonempty and $C$ be a nonempty Borel set in
$\R^d$.

\begin{lemma}\label{L-pass}
Let $W$ be a Borel subset of $C$. For constants $b,c$ suppose
every finite $F\subseteq C$ satisfies
\begin{equation}\label{L-finite}
 \card(F+S)\ge b\card F+c\card(F\cap W).
\end{equation}
Then every probability with $\mu(C)=1$ satisfies
$V_\mu(S)\ge b+c\mu(W)$.
\end{lemma}

\begin{proof}
First put arbitrary nonnegative weights on finitely many points of
$C$. At each level $v\ge0$ take $F$ to consist of the points with
weight greater than $v$. Integrating in $v$ gives the weighted
inequality. Each point of the sumset counts with the largest
weight among its representations.

Take a basis over the rationals for the rational span of all
differences $x-y$ with $x,y\in S$. Divide all basis vectors by one common positive
integer so each difference has integer coordinates in the resulting
basis. Let $G=G_N$ consist of the integer combinations of these
vectors with coefficients between $-N$ and $N$. They are distinct.
In rank zero take $G=\{0\}$.
As $N$ tends to infinity, the ratio $\card(G+S)/\card G$ tends to one. To see this, subtract
one label from $G+S$. The result contains $G$ and lies in a box
enlarged by a fixed number of steps in each coordinate.

Let $\lambda_g$ be the law of $t-g$ for $t$ of law $\mu$, and set
$\lambda=\sum_{g\in G}\lambda_g$, $p_g=d\lambda_g/d\lambda$.
For $\lambda$-almost every $u$ give weight $p_g(u)$ to $u+g$ for
each $g\in G$. All positive weights lie in $C$ almost everywhere.
Integrate the finite weighted inequality with respect to $\lambda$.
The right side in \eqref{L-finite} becomes $\card G(b+c\mu(W))$.
For a fixed $q\in G+S$ the left side counts
\[
 \int\max_{g+x=q} p_g\,d\lambda\le V_\mu(S),
\]
since the relevant $\lambda_g$ are the $\mu_x$ translated by the
common vector $-q$. Thus $\card(G+S)V_\mu(S)\ge\card G(b+c\mu(W))$.
Divide by $\card G$ and pass
to the limit.
\end{proof}

For any finite set $S\subset\R^d$ and any nonempty Borel set $C\subseteq\R^d$ this gives the identity
\begin{equation}\label{L-inf}
 \inf_{\mu(C)=1} V_\mu(S)
   =\inf_{\varnothing\ne F\subseteq C,\ F\ {\rm finite}}
       \frac{\card(F+S)}{\card F}.
\end{equation}
Here $\mu$ runs over the Borel probability measures. The lemma with $c=0$ gives one inequality, and uniform measures on finite sets give the other.
For $S=\varnothing$ both sides are zero.

\section{The light count against finite sets}\label{sec:finitecount}

In this section and the next $S\subseteq\partial K$ is a set such that no light serves three of its points. We prove
$\card(F+S)\ge m(S)\card F$ for every finite $F\subset U$, and hence the first inequality of Theorem~\ref{measure}. The argument also gives a strict estimate
when $U\cap\operatorname{supp}\mu$ is connected.

\begin{proposition}\label{L-connected}
Let $S$ consist of extreme points of $K$, no three of which share a light, let some light serve two of them, and let $\mu$ be a Borel probability measure with $\mu(U)=1$ such that
$C=U\cap\operatorname{supp}\mu$ is connected. There is a nonempty relatively open $W\subseteq C$, depending only
on $K,C,S$, such that
\[
 V_\mu(S)\ge m(S)+2^{-\card S}\mu(W).
\]
\end{proposition}

We give the finite argument in detail to locate the gain that will
survive the passage to a measure on a possibly thin support.
Take any $C\subseteq U$ and finite $F\subseteq C$. Fix a subset
$T\subseteq S$ of odd size $2p+1$. We will prove
\begin{equation}\label{L-odd}
 \card(F+T)\ge (p+1)\card F.
\end{equation}
For connected $C\ne\varnothing$, extreme labels and $p\ge1$
we will find a nonempty relatively open $W\subseteq C$ such that
for every such $F$
\begin{equation}\label{L-gap}
 \card(F+T)\ge (p+1)\card F+2^{-p-1}\card(F\cap W).
\end{equation}

\subsection*{Images and their multiplicities}

The case $p=0$ of \eqref{L-odd} is immediate. Take $p\ge1$.
As in Sections~\ref{sec:count}--\ref{sec:odd} use two partial maps on $T$.
For $t\in F$ and $i\ne j$ let
\[
 L(i)=j\iff t-i\text{ lights }j,\qquad
 D(i)=j\iff t+j-i\in F .
\]
The first map uses illumination in $K$. The second now tests only
the finite set. We have $D\subseteq L$, since $t-i$ already
lights $i$ and cannot light two further labels.
Reciprocal $D$-arrows require short pairs by subtraction. Short
pairs form a matching, since given $v,v+2(j-i),w,w+2(k-i)\in U$,
the translation taking $i$ to $(v+w)/2$ also takes $j,k$ into $U$.
No directed triangle $i\to j\to k\to i$ occurs in $D$. With
$a=(i+j+k)/3$ we have
\[
 t+i-a=\tfrac23(t+i-k)+\tfrac13(t+k-j)\in U
\]
and similarly for the other two points, a contradiction.

Extend the short pairs to a partition of $T$ into $p$ pairs and
one singleton $z$. Independently and uniformly select one member
of each pair for $Q$. At fixed $t$ let
$A=T\setminus(Q\cup L(Q))$ be the missed labels, with undefined
values ignored. For a set of labels $B$ write $e(B)$ for the number
of $D$-arrows within $B$. Then
\[
 2\card(F+Q)\ge 2p\card F-\sum_{t\in F}e(Q)
\]
by the first two terms of inclusion and exclusion.

For $a\in A(t)$ count $t+a$, necessarily outside $F+Q$. If
$t+a=t'+b$ with both representations counted, then $b\in A(t)$.
Indeed if $t-i$ lit $b$ with $i\in Q$, so would
$t'-i=t-i+a-b$, by combining an interior step from $b$ with $a$
by convexity. Also $t+a-b\in F$ gives $D(b)=a$ when $a\ne b$.
Thus the multiplicity at $t+a$ is at most one plus the indegree
$h$ of $a$ in $D$ restricted to $A(t)$. Sum $2/(1+h)\ge2-h$.
If $J_Q$ counts points of $(F+T)\setminus(F+Q)$ not counted at all,
we get
\[
 2(\card(F+T)-\card(F+Q))\ge
 \sum_{t\in F}(2\card A-e(A))+2J_Q .
\]
Consequently
\begin{align}
 2\card(F+T)-(2p+1)\card F
   &\ge \sum_{t\in F}\E_Q\Phi(t,Q)+2\E_Q J_Q,\label{L-count}\\
 \Phi(t,Q)&=(\card A-1-e(Q))+(\card A-e(A)).\notag
\end{align}
Lemma~\ref{comb} gives
$\E_Q\Phi(t,Q)\ge1$, strictly if any paired label has undefined $L$.
Its proof uses only $D\subseteq L$, partial maps with no loops,
absence of directed triangles in $D$ and separation of reciprocal
$D$-pairs by the selections. These hold for our finite test.
This proves \eqref{L-odd}.

\subsection*{A fixed relatively open set}

Suppose $C$ is connected and nonempty and all labels are extreme.
If some paired $i$ has undefined $L(i)$ throughout a nonempty
relatively open $W\subseteq C$, the lemma improves the mean by
at least $2^{-p}$ there by integrality on the $2^p$ choices.
This proves \eqref{L-gap}. Here $L$ makes sense on all of $C$.
Otherwise for each paired $i$ the relative closures of
\[
 O_j=\{t\in C:t-i\text{ lights }j\},\quad j\in T\setminus\{i\},
\]
cover $C$.

First suppose there is a paired label $i'$ with
$(C+i')\cap(C+z)=\varnothing$. Let $i$ be its partner.
Choose a linear functional $\ell$ strictly maximized at $i$ among
the labels in $T$ and taking distinct values there, by extremality
and perturbation. Take $W$ where $\ell(t)-\inf_C\ell$ is less than
the minimum positive gap between label values. At every
$t\in F\cap W$ the $D$-arrows strictly increase $\ell$ on labels,
so $D(i)$ is undefined. The missed set $A$ is nonempty, since
$p$ selected lights hit at most $2p$ labels. Its arrows are acyclic,
so the second bracket of $\Phi$ is at least one. The first bracket
is nonnegative, since it counts $p$ minus the sum of $e(Q)$ and the
number of distinct $L$-images of $Q$ outside $Q$.

If $\Phi\ge2$ for some choice, its mean is at least $1+2^{-p}$.
Otherwise the first bracket always vanishes. Hence $v=L(i)$ exists
and is in $\{i',z\}$. An undefined value would waste a selection
and a value in another pair would waste one when $i,v$ are both
selected, since $D(i)$ is undefined. There is no $D$-arrow into $v$.
An arrow from a different pair would duplicate the image $v$
when its source and $i$ are selected together. Within $\{i,i',z\}$
the only remaining possibility would join $i'$ and $z$, excluded
by the assumed disjointness.

Thus $t+v$ has a unique representation in $F+T$. For every selection
containing $i$, this point is outside $F+Q$ and uncounted, since $v$
is lit. These omissions are distinct across such $t$ by uniqueness.
Thus each $t$ in this second alternative adds at least one to
$2\E_Q J_Q$. Together the alternatives prove \eqref{L-gap}.

In the remaining case $C+z$ meets every $C+i$ for paired $i$.
For fixed paired $i$, the set $O_z$ is nonempty. The relative closure
of $O_z$ is disjoint from that of each other $O_j$. Indeed at a
common closure point, $t-i$ still lights $i$ since $t\in U$.
It lies in the closures of the cones of lights of $z,j$.
A small positive multiple of a common light for $z,j$ added to
$t-i$ would illuminate all three, since an open convex cone
contains its sum with its closure. This is the separation of
lighting regions in Section~\ref{sec:odd}, now relative to $C$.
Connectedness and the finite cover by closures force all $O_j$
other than $O_z$ to be empty. Varying $i$, the translates $C+i$
for paired labels are mutually disjoint.

Choose $\ell$ uniquely maximized among the labels at $z$. For
$t$ in the relatively open set $W$ where $\sup_C\ell-\ell(t)$
is less than the smallest gap from $z$ to another label,
$t+z$ has no other representation with input in $C$. Hence
$\card(F+T)\ge2p\card F+\card(F\cap W)$, giving \eqref{L-gap}.

\subsection*{Combining the components}

Use the compatibility graph on $S$. By Section~\ref{sec:lights},
$m(S)=\card S-\nu_G$ for maximum matching size $\nu_G$.
For a Tutte--Berge maximizing deletion set $B$ of largest size,
all components of $G-B$ are odd and
\[
 m(S)=\frac{\card S-\card B+\card\{\text{components of }G-B\}}2.
\]
Different components have disjoint unions of translates of $U$.
Summing \eqref{L-odd} over them gives $\card(F+S)\ge m(S)\card F$.

If $B$ is nonempty and the labels are extreme, any one deleted label
has an exclusive set $W$ obtained by maximizing a functional there
among labels and taking inputs near its supremum on $C$ as above.
If $B$ is empty and a compatible pair exists, one component
has size at least three and supplies \eqref{L-gap} for connected $C$.
Either way the coefficient $2^{-\card S}$ suffices.
Lemma~\ref{L-pass} with $C=U$ and $c=0$ gives $V_\mu(S)\ge m(S)$ for every $\mu$.
For the proposition use Lemma~\ref{L-pass} on $C=U\cap\operatorname{supp}\mu$.
Every nonempty relatively open $W$ there has positive mass since
$\mu(C)=1$. Pairwise antipodal labels require separate lights and
their translates of $U$ are disjoint. This proves
the first inequality of Theorem~\ref{measure}, including the immediate empty case, its last statement, and Proposition~\ref{L-connected}.

\section{A gap that does not depend on the measure}\label{sec:gap}

We prove the second inequality of Theorem~\ref{measure}. Let $S$ consist of extreme points of $K$, no three of which share a light, and suppose
that some light serves two points of $S$. We find a constant $\delta(K,S)>0$ such that
\begin{equation}\label{M-finitegap}
 \card(F+S)\ge (m(S)+\delta(K,S))\card F
 \quad\text{for every finite }F\subset U .
\end{equation}
By Lemma~\ref{L-pass} this gives $V_\mu(S)\ge m(S)+\delta(K,S)$ for every Borel probability measure $\mu$ with $\mu(U)=1$. For normalized
volume the strict inequality is part of Theorem~\ref{main}. The proof uses coincidences of three or more representations and a bounded descent.

\subsection{Two estimates on an odd set}

Fix $T\subseteq S$ of odd size $n=2p+1$, $p\ge1$. We will
prove that
\[
 G=2\#(F+T)-(n+1)\#F
\]
is at least a positive constant times $\#F$, uniformly over finite
nonempty $F\subset U$. At $t\in F$ use the two partial maps on
distinct labels of $T$ from Section~\ref{sec:finitecount},
\[
 D(i)=j\iff t+j-i\in F,\qquad
 L(i)=j\iff t-i\text{ lights }j .
\]
They are single valued by the lighting hypothesis and $D$ is a
restriction of $L$. Write $i\to j$ for $D(i)=j$ and $r$ for
the number of missing labels (undefined $D$). Call $t$ full
if $r=0$. A reciprocal pair must be short, short pairs form
a matching and directed triangles are impossible, by
Section~\ref{sec:finitecount}. We also use the following one-step observation. If $i\to j\to k$ on three distinct
labels, then at $t+k-j$ the label $i$ is missing with $L(i)=j$.
Indeed adding $k-j$ to a light of $j$ preserves illumination of $j$
by convexity. An arrow $i\to j$ at the new input would require $t+k-i\in F$,
impossible since $t-i$ already lights $i,j$.

Extend the short pairs to a partition into $p$ pairs and a singleton
$z$. Select one from each pair independently and uniformly for $Q$.
At an input $t$ put $W=T\setminus(Q\cup L(Q))$, ignoring undefined
values (this set was called $A$ in Section~\ref{sec:finitecount}), and let $e(B)$ count arrows of $D$ within $B$. Write
\[
 \Phi=(\#W-1-e(Q))+(\#W-e(W)),\qquad
 A=\{t\in F:\E_Q\Phi>1\}.
\]
Both brackets are nonnegative. The first counts $p$ less the sum
of $e(Q)$ and the number of distinct $L$-destinations from $Q$
outside $Q$. The second counts members of $W$ without an arrow
into $W$. By the finite image count \eqref{L-count} and
Lemma~\ref{comb},
\[
 G\ge\sum_{t\in F}(\E_Q\Phi-1),\qquad \E_Q\Phi\ge1.
\]
Thus by integrality on the $2^p$ choices,
\begin{equation}\label{M-bad}
 G\ge2^{-p}\#A.
\end{equation}

\begin{lemma}\label{M-cross}
If $i,j$ belong to two different pairs, $D(i)$ is undefined
and $L(i)=j$, then $t\in A$.
\end{lemma}
\begin{proof}
First suppose no choice gives $\Phi=0$. Prescribe $i,j$ in $Q$.
We can complete it to meet every directed cycle.
Reciprocal cycles are automatically met. Any $s$ longer cycles
avoiding $i,j$ have at least $4s$ vertices by disjointness
and the triangle exclusion. At most three vertices are unavailable
(the two partners and $z$), so these cycles meet at least
$\lceil(4s-3)/2\rceil\ge s$ available pairs. Apply Hall's theorem
as in Lemma~\ref{comb}. Now $W$ is nonempty since $p$ lights
hit at most $2p$ targets. Its arrows are acyclic, so the second
bracket is positive. The selection of $i$ contributes to the first
bracket, since its $L$-destination is selected and it has no
$D$-arrow. Thus some choice has $\Phi\ge2$.

When some choice gives zero, we need one unused contribution in
the proof of Lemma~\ref{comb}. We detail how we use its count.
Set aside pairs sending $L$-arrows to each other. Write $P$ for
the number of remaining pairs, $H$ for the number of $L$-arrows
from them to set-aside pairs, and $J$ for the number of undefined
$L$-values among those remaining pairs. In the notation of that
proof $N$ counts exceptional vertices, those in the last loss
case with their two remaining predecessors paired together.
The proof gives
\[
 P\ge3,\qquad 2N\le P-3,\qquad
 8\E_Q\Phi\ge 2P+3H+5J-N.
\]
For $P=3$ it also gives $H\ge1$. Thus the bound exceeds eight
except possibly at $P=4$, $N=H=J=0$.

The pair containing $i$ was not set aside since $L(i)=j$.
Neither was that of $j$, since $H=0$. In the decomposition
of $\Phi$ in that proof, in addition to the terms for unselected
vertices, a selected vertex with undefined $D$ and selected
$L$-destination contributes one. For $i$ this is worth two units
in $8\E_Q\Phi$. At most one was used in the displayed bound.
Indeed the only loss charged against such contributions is in the case
of a single remaining predecessor $u$ of $v$ with $D(v)=u$,
where only one of the two units is spent. For $u=i$ this can
occur only at $v=j$. The other unit therefore improves the
bound to at least nine.
\end{proof}

Let $A^+=F\cap(A+T-T)$. It contains $A$ and has size at most
$n^2\#A$. Outside $A^+$, if $i\to j$ between different pairs
then $j$ is missing. Indeed a further step $j\to k$ could not
return to $i$, since reciprocal arrows are paired. The one-step
observation and Lemma~\ref{M-cross} would put $t+k-j$ in $A$.

For $u\in F+T$ let $l(u)$ count its representations. We have
the exact identity
\begin{equation}\label{M-surplus}
 G=\sum_{t\in F}(r(t)-1)+\sum_{u\in F+T}(l(u)-1)(l(u)-2).
\end{equation}
Indeed $\sum l=n\#F$, while $\sum l(l-1)=\sum_t(n-r(t))$
by counting ordered coincidences.

At a full input outside $A^+$ the arrow $z\to a$ must be
followed by $a\to a'$ for the partner $a'$ of $a$.
A return to $z$ is impossible by absence of a short mate for $z$,
and the preceding exclusion rules out every other pair.
Now $a'\to a$, since returning to $z$ would close a triangle.
Thus $t+a$ has representations via $a,a',z$.
Assign the negative unit of this input in \eqref{M-surplus} to
its representation via $a$. These assignments are distinct.
Any output used has $l\ge3$ and one representation via $z$,
so at most $l-1$ units are assigned, covered by $(l-1)(l-2)$.

Let $B$ be the remaining sum of the output terms after these
assignments. Put $R=\{t:r(t)\ge2\}$. Only full inputs inside
$A^+$ can still contribute negatively. Thus
\begin{equation}\label{M-bound}
 \#R+B\le G+\#A^+,\qquad \#A^+\le n^2 2^p G.
\end{equation}

\subsection{Bounded descent}

Suppose $n\ge5$. Choose a linear functional $\ell$ strictly
maximized among the labels at $z$, taking distinct values there
and on all remaining labels. This is possible by separation of
$z$ from the convex hull of the other labels and perturbation.
Write $\eta$ for the minimum positive gap between label values
and put $D_0=\lceil(\max_K\ell-\min_K\ell)/\eta\rceil$.

Every $t$ outside $R\cup A^+$ has an arrow $i\to j$ with
$\ell(j)<\ell(i)$. Otherwise all arrows strictly increase.
Then $z$ is missing and all paired labels are defined.
No arrow can join two different pairs. The higher member of
every pair must therefore send to $z$. Selecting these members
duplicates an image outside $Q$ since $p\ge2$, giving a positive
first bracket in $\Phi$. Every choice gives a positive second
bracket since $W$ is nonempty and acyclic. This puts $t$ in
$A$, a contradiction.

Moving to $t+j-i$ decreases $\ell$ by at least $\eta$.
In at most $D_0$ moves we reach $R\cup A^+$. Each starting point
differs from its endpoint by an integer combination of the $n-1$
vectors $i-z$ with coefficients of magnitude at most $D_0$.
No linear independence is needed. Thus \eqref{M-bound} gives
\[
 \#F\le(2D_0+1)^{n-1}(\#R+\#A^+)
     \le(2D_0+1)^{n-1}(1+2n^2 2^p)G.
\]

\subsubsection*{Three labels}

Let $T=\{z,b,a\}$. By extremality these points are noncollinear.
Take $\ell(a)>\ell(b)=\ell(z)$ with $\ell$ linear, defining
$\eta,D_0$ as above using the positive gap.
At an input with no strictly decreasing arrow, $a$ is missing.
Unless already in $R$, both $b,z$ are defined.
If both send to $a$, the output $t+a$ has three representations.
The one via $a$ cannot have been used since $t$ is not full,
and the one via $z$ is never used. Thus at least one unit
of surplus is left there. The set $C_0$ of such inputs has
$\#C_0\le B$ by injectivity of $t\mapsto t+a$.

Otherwise we have a path $i\to j\to a$ with $\{i,j\}=\{b,z\}$
since the two cannot be reciprocal. Move horizontally to
$t'=t+j-i$. Here $j\to i$. If $t'$ has no decreasing arrow
and lies outside $R$, then $i\to a$. But $t'+a-i$ and $t+a-j$
are then in $F$ and differ by $2(j-i)$, contradicting the
choice of $z$. Thus each horizontal move permits stopping or
a strict descent. At most $2D_0+1$ moves lead to $R\cup C_0$.
The preceding coefficient count now gives
\[
 \#F\le (4D_0+3)^2(\#R+B)
     \le (4D_0+3)^2(1+n^2 2^p)G.
\]

\subsubsection*{Completion of the proof of \eqref{M-finitegap}}

In either case half the reciprocal of the last multiplier of $G$
gives a uniform gain in $\#(F+T)/\#F$ above $(n+1)/2$.
Use the compatibility graph on $S$ as in Section~\ref{sec:lights}.
For a largest maximizing deletion set in the Tutte--Berge formula
all remaining components are odd, and the sum of $(\#T+1)/2$ over
their vertex sets equals $m(S)$. Their sums with $F$ are disjoint.
If any component has at least three labels the preceding gain
therefore suffices. If all are singletons, the deletion set is
nonempty since $S$ contains a compatible pair.

For a deleted label $v$, choose $\ell$ strictly maximized at $v$
among $S$ and let $\eta$ be the minimum gap from $v$ to another
label. If $t+v$ has another representation $t'+j$, move to
$t'=t+v-j$. This increases $\ell$ by at least $\eta$. Using
$D_0$ defined with this gap, the same coefficient argument gives
at least $\#F/(2D_0+1)^{\#S-1}$ exclusive outputs via $v$,
all outside the component sums. This proves \eqref{M-finitegap} and Theorem~\ref{measure}.

\section{The gap in products}\label{sec:gapproducts}

In a product of convex bodies a light serves a target exactly when its components serve the coordinates of the target.
Theorem~\ref{measure} applies in one factor at a time, and random matchings connect the factors.

\begin{corollary}\label{M-prod}
In a nonempty finite product of convex bodies take nonempty sets $S_i$ of extreme
points of the factors with no three sharing a light within each factor and Borel probability measures $\mu^{(i)}$ on
the corresponding interiors. Assume all but at most one factor have a random
matching on $S_i$ with edge probabilities equal to the common
masses of the corresponding translates, that is, the integrals
of their pairwise density minima. Assume also that in all but at
most one factor the positive translate densities agree almost
everywhere relative to the sum of the translates in that factor, that is, at almost every point all densities that are nonzero there are equal.
These two exceptional factors need not coincide.

For any $Y\subseteq\prod_i S_i$ containing a compatible pair
there is a constant $\delta_Y>0$ depending only on the bodies
and $Y$ such that for every tuple of probability measures with these properties
\[
 V_{\otimes_i\mu^{(i)}}(Y)\ge m(Y)+\delta_Y .
\]
For pairwise antipodal sets equality holds without the added constant.
\end{corollary}

By \cite[Theorem 1.4]{PH} the matching assumption holds when each
$S_i$ has at most eight points or at most one pair $x,y$ with
$2(x-y)\in U_i-U_i$, where $U_i$ is the corresponding interior.

\begin{proof}[Proof of Corollary~\ref{M-prod}]
It suffices to use the projections of $Y$ in place of the $S_i$,
since the hypotheses pass to these subsets. Write $f_{i,a}$ for
the translate densities relative to the sum of the translates in
factor $i$, and $w_i(a,b)$ for their common mass, with $w_i(a,a)=1$.
Represent $a$ by the set of pairs $(u_i,t_i)$ with
$0\le t_i<f_{i,a}(u_i)$, using the product of that reference
measure with Lebesgue measure. For any collection $Z$ of tuples
in any subproduct write $B(Z)$ for the measure of the union of
the corresponding products of representing sets. Two such products
meet in measure $Q(x,y)=\prod_i w_i(x_i,y_i)$ over the relevant
factors. We first work without the density restriction.

Let $\delta$ be the minimum of one and all the constants from
Theorem~\ref{measure} for subsets of the projections of $Y$ that
contain a compatible pair. There are finitely many such subsets.
In any subproduct, if all factors except possibly $i$ admit
the stipulated matchings, then $B(Z)\ge m(Z)$. Moreover whenever
$x,y\in Z$ differ in factor $i$,
\begin{equation}\label{M-pair}
 B(Z)-m(Z)\ge\delta Q(x,y).
\end{equation}
Indeed, draw independent matchings outside $i$. The classes of a matching are its pairs and the unmatched points. For each tuple of
classes, one from each factor other than $i$, take the set $T$ of labels in factor $i$
attached to it by $Z$. Use $m(T)$ lights in factor $i$, extending
them to the class tuple by concatenation. Positive common mass
implies compatibility and steps may be shortened. The sum of the
$m(T)$ bounds $m(Z)$, allowing identical sets to count separately.
For a single factor use one empty tuple of preceding classes.

The expected sum of the corresponding envelopes in factor $i$
is at most $B(Z)$. This is the slicing in \cite[Lemma 7.1]{PH}
with $i$ last. Integrate the count of preceding class tuples
meeting the projection restricted to last labels present at a
point $(u_i,t_i)$ of the last factor. Each preceding factor has the
expected class bound by subtracting pair probabilities, since the sum of all pair minima of finitely many densities is at least
the sum of all of them except a largest one, pointwise. Iteration
therefore bounds the expectation by the union measure.
If $Q(x,y)>0$, with probability at least $Q(x,y)$ the two tuples
agree in all preceding classes, since one factor was omitted
from the product of probabilities. On that event a set $T$
contains the two distinct compatible labels in coordinate $i$,
giving the saving $\delta$ by Theorem~\ref{measure}.
This proves \eqref{M-pair} and the weak bound.

When every factor of the subproduct admits the matching and $Z$
contains a compatible pair, let $q_Z$ be the largest $Q$ on distinct
tuples of $Z$ and $N_Z=\binom{\#Z}{2}$. Taking a differing factor
of a maximizing pair last gives a saving of at least $\delta q_Z$.
On the other hand the first two terms of inclusion and exclusion
and a saving of one light give
\[
 B(Z)-m(Z)\ge 1-N_Zq_Z.
\]
Together the two bounds give a gap at least $\delta/(N_Z+\delta)$.

For the full product with at least two factors, fix a factor $A$
outside which all required matching laws exist. At each label $a$
in this factor let $Y_a$ be the fiber projected onto the remaining
factors. Put $\beta$ equal to the minimum of one and the preceding
gap bounds for fibers containing compatible pairs. Then
\[
 \sum_a B(Y_a)\ge m(Y)+\beta .
\]
Indeed we can light each fiber separately. If none contains a
compatible pair then their counts sum to $\#Y$, while the assumed
compatible pair in $Y$ still saves one light.
Each fiber contributes its union measure unchanged upon adjoining its
fixed label. Write $N$ for the number of unordered pairs in $Y$
with different $A$-labels and $q$ for the largest $Q$ on these
pairs, taking zero when there are none. The intersections between
different fiber unions cost at most the sum of their cross-pair
intersection measures. Hence
\[
 B(Y)-m(Y)\ge\max(\beta-Nq,\delta q)
            \ge\frac{\beta\delta}{N+\delta},
\]
using \eqref{M-pair} with $i=A$. A single factor already follows
from Theorem~\ref{measure}.

Finally restore the density hypothesis. For fixed base coordinates
the representing products are boxes anchored at zero. All
positive-volume boxes agree in all but at most one side length.
They are nested and the union has the largest volume. Integration
therefore gives $B(Y)=V_{\otimes_i\mu^{(i)}}(Y)$ irrespective of
the choice of $A$. Taking a minimum over the finitely many choices
of $A$ gives a common positive constant depending only on the
bodies and $Y$. The pairwise antipodal case follows from
disjoint interiors.
\end{proof}

\section{Deleting targets in products}\label{sec:deletion}

We prove Theorems~\ref{N-class} and~\ref{N-comparison}. All target
sets are finite boundary sets. In this section $Y$ is a set of targets, $K$ is the convex body whose boundary contains it, and $U$ is the interior of $K$.
For $Y\subseteq X\times S$ this is the product body. An \emph{interior probability} is a Borel probability measure $\mu$ with $\mu(U)=1$. We use the words lit, laminar, reduction and compatibility graph as in Section~\ref{sec:intro}.
Two distinct targets are compatible if they are lit together, and incompatible pairs are antipodal.
Throughout, a triple consists of three distinct points. The first result gives the least size at which a reduction can fail.

\begin{theorem}\label{N-sharp}
For $S$ with compatibility graph the four-vertex path, the least
size of a subset $Y\subseteq X\times S$ without a reduction, over
all finite sets $X$ of boundary points of convex bodies with no lit triple, is seven. If the compatibility
graph of $X$ must be triangle-free, it is nine.
\end{theorem}

The next estimate is useful even when reduction fails.
It strengthens the argument of Lemma~\ref{increment} for finite sets.
We use it also on the examples proving Theorem~\ref{N-class}.

\begin{theorem}\label{N-inc}
Let $Y$ be a finite set of boundary points of a convex body $K$, and let $Q\subseteq Y$ with $\card Q<m(Y)$. For every interior
probability $\mu$,
\[
 V_\mu(Y)\ge V_\mu(Q)+1 .
\]
If some linear functional attains its maximum on $Y$ at two or more
points and at no point of $Q$, the bound holds with a further positive
constant depending only on the body, $Y$ and $Q$.
\end{theorem}

In Theorem~\ref{N-comparison}, for targets in convex position, meaning that each is a vertex of
their convex hull, \eqref{N-comp} gives equality precisely for pairwise
antipodal sets. The reverse implication follows from disjointness
of the open translates. The comparisons extend Theorem~\ref{measure}
to some families with lit triples. The product estimate of Section~\ref{sec:gapproducts}
uses product laws and additional hypotheses on the factors.

\subsection{Finite expansions and the increment}

We need two lemmas for the measure comparison. For a nonempty
finite set $F\subset U$ write $F+Y$ for its sumset with $Y$.
With the uniform probability on $F$ the envelope has mass
$\card(F+Y)/\card F$.

\begin{lemma}\label{N-pass}
Suppose $Q\subseteq Y$, $Y\ne\varnothing$, and
\[
 \card(F+Y)-\card(F+Q)\ge b\card F
\]
for all finite $F\subset U$. Then $V_\mu(Y)-V_\mu(Q)\ge b$
for every interior probability.
\end{lemma}
\begin{proof}
We adapt Lemma~\ref{L-pass} to the difference. For weights on
a finite set use their common superlevel sets for $F$ and
integrate in the level. Each cardinality on the left becomes a
sum over outputs of the maximum input weight among their
representations. The right side is $b$ times the total weight.

Take a basis over the rationals of the rational span of label
differences, dividing the basis vectors by a common positive
integer so these differences have integer coordinates. Let $G$ be
the set of integer combinations with coefficients in $[-N,N]$.
These are distinct. Use $G=\{0\}$ in rank zero. As $N$ grows,
the size of the union of $G+y$ over $Y$, divided by $\card G$,
tends to one, as does the corresponding ratio for the intersection
over any nonempty subset. Indeed the finitely many shifts relative
to any one translate affect only bounded layers of the box.

Let $\lambda$ be the sum over $g\in G$ of the laws of $t-g$
for $t$ of law $\mu$. At base point $u$ assign to $u+g$ the
density of the corresponding law relative to $\lambda$.
Almost everywhere all positive weights are on $U$. Their total
weight integrates to $\card G$. For an output $u+p$, the integrated
maximum for $Y$ is at most $V_\mu(Y)$, since for $g+y=p$ the
corresponding law is the translate by $-p$ of $\mu_y$, the law
of $t+y$. For $p\in\bigcap_{q\in Q}(G+q)$ the analogous integral
for nonempty $Q$ is exactly $V_\mu(Q)$, since all its labels occur.
Thus the integrated difference gives
\[
 \card(G+Y)V_\mu(Y)-
 \card\Bigl(\bigcap_{q\in Q}(G+q)\Bigr)V_\mu(Q)\ge b\card G,
\]
omitting the subtracted term for empty $Q$. Divide and pass to the limit.
\end{proof}

Here is a way to pass a gain on a face to the full family.
\begin{lemma}\label{N-threshold}
Let $Q\subseteq Y$ and suppose that for every finite $G\subset U$
\[
 \card\bigl((G+Y)\setminus(U+Q)\bigr)\ge k\card G .
\]
Let $T$ be the nonempty set of maximizers on $Y$ of a linear
functional $\ell$. Suppose for some $\delta>0$ that
\[
 \card(G+T)-\card(G+(T\cap Q))\ge(k+\delta)\card G
\]
for all these $G$. Then $V_\mu(Y)-V_\mu(Q)\ge k+\gamma$
for a constant $\gamma>0$ independent of $\mu$.
\end{lemma}
\begin{proof}
If $Q\subseteq T$, apply Lemma~\ref{N-pass} directly.
Otherwise put $q=\card(Q\setminus T)$, $b=\max_Y\ell$,
$\eta=b-\max_{Q\setminus T}\ell>0$, and
$D=1+\lfloor(\max_K\ell-\min_K\ell)/\eta\rfloor$.
For a finite $F\subset U$ write
\[
 C=(F+Y)\setminus(F+Q),\qquad E=\card C-k\card F .
\]
Let $G$ consist of inputs of $F$ at height at least $h$ under
$\ell$, and write $N(h)=\card G$. Inputs below $h$ supply at
least $k(\card F-N(h))$ points of $C$ below $h+b$, by the first
hypothesis. In $G+T$, all points are at or above $h+b$. Those
with a representation by $T\cap Q$ must use an input of $G$,
and those represented via $Q\setminus T$ an input of height at
least $h+\eta$. Therefore at least
$(k+\delta)N(h)-qN(h+\eta)$ further points of $C$ remain.
It follows that $\delta N(h)\le E+qN(h+\eta)$. Starting at
$\min_K\ell$ and iterating $D$ times gives
\[
 E\ge\gamma\card F,\qquad
 \gamma=\delta\bigg/\sum_{j=0}^{D-1}(q/\delta)^j.
\]
Apply Lemma~\ref{N-pass}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{N-inc}]
Let $G\subset U$ be finite. For $t\in G$ select the first $i$ in a fixed order on $Y$ missed
by every $t-q$, $q\in Q$. Such an $i$ exists since $\card Q<m(Y)$.
As in the proof of Lemma~\ref{increment}, the outputs $t+i$ are distinct and outside
$U+Q$. Indeed for each $q$ a supporting normal at $i$ evaluates
nonnegatively on $t-q$, by separating the ray from the interior.
If $t+i=s+j$, this normal also evaluates nonnegatively on
$s-q=t-q+i-j$. Thus $i$ remains eligible at $s$. For two selected
outputs interchange $i,j$ and use priority to get $i=j$ and $s=t$.
This proves the first hypothesis of Lemma~\ref{N-threshold} with $k=1$,
which alone suffices for the weak bound by Lemma~\ref{N-pass}.

For the second part let $T$ be the set of maximizers of the given functional on $Y$. For distinct $v,w\in T$, decompose $G$ into maximal strings of
consecutive points at step $v-w$. Each has at most
$L=1+\lfloor\operatorname{diam}(K)/\|v-w\|\rfloor$ members.
The two translates together have one extra point per string.
Thus $\card(G+T)\ge(1+1/L)\card G$. If $T$ avoids $Q$, the second
hypothesis holds and the uniform improvement follows.
\end{proof}

\subsection{Reduction and comparison}

A light serving any term with positive coefficient in a convex
combination serves the combination as well, by scaling the step
by that coefficient. Hence a smallest subset preserving the light
count is in convex position. We can also start by restricting to
the vertices of the hull.

\begin{lemma}\label{N-reduction}
If $Y$ admits a reduction then \eqref{N-comp} holds.
\end{lemma}
\begin{proof}
Choose a smallest reduction $R$. It is in convex position since
a further deletion cannot introduce a lit triple. By
Theorem~\ref{measure}, $V_\mu(Y)\ge V_\mu(R)\ge m(R)=m(Y)$.
If $R$ contains a compatible pair, the uniform gap follows by
the proof in Section~\ref{sec:gap}. The gap in Theorem~\ref{measure} is stated for
extreme points of the body. Its proof uses extremality only to
separate the unpaired label from the other labels of an odd subset,
to ensure noncollinearity of three labels, and to separate a deleted
label in the final graph argument. Convex position supplies all
three facts. In particular none of the separating functionals needs
to expose a point of the whole body.

If $R$ is pairwise antipodal but two vertices of $\conv Y$ are
compatible, there is a vertex $v$ of $\conv Y$ outside $R$.
Take $T=\{v\}$, $Q=R$ and $k=0$ in Lemma~\ref{N-threshold},
using a functional exposing $v$ among the labels. The second
hypothesis holds with $\delta=1$, proving the gain.
\end{proof}

A light serves a family in a product exactly when its components
serve the corresponding projections. In the reverse direction
concatenate lights and shorten their steps by convexity.
For $Y\subseteq X\times S$ call the fiber at $x$ a row and the
fiber at $s$ a column. We also say row for the point $x$ itself, and entry for a point of $Y$.

\begin{proof}[Sufficiency in Theorem~\ref{N-class}]
It suffices that the $J(s)$ occurring together in each row be
laminar, still using maximal lit sets on all of $S$.
In each row keep one representative of each distinct minimal
$J(s)$ occurring there. The collections retained in a row are
pairwise disjoint. Therefore two retained entries of the same row
are incompatible, since a compatible pair extends to a maximal
lit set. A light meets at most two rows, so the retained subset
has no lit triple.

For each light on this subset, extend the second labels served by
it to a maximal lit subset of $S$. Use a second direction serving
that set, keeping the first direction fixed. Every discarded
$(x,t)$ has a retained $(x,s)$ with $J(s)\subseteq J(t)$.
Every modified light serving that representative now serves
$(x,t)$ too. All replacements work simultaneously, proving the
reduction. This gives the second condition, which implies the
third once the six-point example has been constructed.
\end{proof}

\subsection{Testing necessity with a path and a chord}\label{N-examples}

\begin{proof}[Necessity in Theorem~\ref{N-class}]
Take $r=2$ or $3$. Use a path of rows $v_1,\ldots,v_{2r+1}$
and one extra row $x$. Join $x$ to the two endpoints and to
$v_j$, where $j=2$ for $r=2$ and $j=4$ for $r=3$.
The larger graph is triangle-free. The smaller has just the triangle
$x,v_1,v_2$.

To realize the graph, use a product of pentagons, one for each
nonedge. Use vertices
\[
 L=(-1,0),\quad O=(0,-1),\quad R=(1,0),\quad
 (1,2),\quad(-1,2).
\]
Assign the endpoints of the nonedge to $L,R$ in either order,
and all other rows to $O$. The first coordinate separates $L,R$
antipodally. Directions $(1,2)$ and $(-1,2)$ serve $L,O$ and
$R,O$ respectively, by the strict inequalities
$|u|<1$, $|u|-1<v<2$ for interior points $(u,v)$.
This gives the specified pairs. Each row has a nonneighbor, so
the resulting tuples of extreme points are distinct.

For the smaller graph add one factor. In the affine space of a
probability triangle $\Delta$ with a height coordinate, use the
convex hull of the base $\Delta\times\{0\}$ and the three edge
midpoints at height one. Give $x,v_1,v_2$ distinct top vertices
and the other rows the same vertex as $x$. No direction serves
all three top vertices, since all three barycentric increments
would have to be positive. For any one or two, take increments
summing to zero and positive in the zero coordinates of those
vertices. With sufficiently large downward speed, each ray reaches
the relative interior of the base. The open segment to that point
is interior, since a supporting plane at a point of the segment
would contain the base and a top vertex. Thus pairs are preserved
and no lit triple remains. All rows in both constructions are
extreme in their product body.

Suppose $J(a),J(c)$ intersect and are incomparable. Thus $a,c$ are
compatible and there are maximal lit sets $D,E$ in $S$ with
$a\in D$, $c\notin D$, $c\in E$, $a\notin E$.
Use the following rows of $Y$:
\[
\begin{array}{c|cccccccc}
r&x&v_1&v_2&v_3&v_4&v_5&v_6&v_7\\\hline
2&\{a,c\}&D&\{a\}&\{c\}&\{c\}&E&-&-\\
3&\{a,c\}&D&\{a\}&\{a\}&\{a\}&\{c\}&\{c\}&E
\end{array}
\]
Consecutive path rows are jointly lit, so $r+2$ lights suffice.
With $r+1$ lights the $2r+1$ path rows force exactly one light
meeting $x$, covering both its entries and one whole path row.
Indeed such a light meets at most one path row and each other
light meets at most two. All other path rows would have to be
paired consecutively. Removing $v_j$ leaves two odd segments,
so the row served with $x$ must be an endpoint. This contradicts
maximality of $D$ or $E$. Thus $m(Y)=r+2$.

The two entries of $x$ and the entry of $v_j$ form a lit triple.
Removing either entry of $x$ allows the other to join the appropriate
endpoint, leaving an even path. Removing the entry of $v_j$ instead
lets the two endpoints serve the two entries of $x$ separately,
leaving two even segments. Each deletion therefore permits $r+1$
lights. Every reduction would have to omit at least one of those
entries, which is impossible. This proves necessity in both tests.

When $S$ has no lit triple, the maximal lit sets are exactly its
edges and isolated vertices. The collections are laminar precisely
when every edge has an endpoint of degree one, which proves the
last assertion.
\end{proof}

Notice that \eqref{N-comp} holds with a uniform gain on these examples
even for arbitrary $D,E$ as above. Take one target from every
odd-indexed path row. They are pairwise antipodal, and their number
is $r+1$. Row $x$ consists of two entries and is exposed by a
functional on the first factor, since $x$ is a vertex there.
Apply Theorem~\ref{N-inc}.

For a four-vertex path $b,a,c,d$ as the compatibility graph of $S$,
replace $D,E$ by $\{b\},\{d\}$ respectively. The argument still
applies, since neither endpoint can be served along with both
$a,c$. This gives the examples of sizes seven and nine in
Theorem~\ref{N-sharp}.

\subsection{The four-vertex path}

Here the edges in $S$ are exactly $ba,ac,cd$, and a label is a point of $S$. Each of the four
labels is exposed in $\conv S$. Indeed if a label is a convex
combination of others, each positive contributor must be compatible
with it. Every light at such a contributor also serves the combination,
so no contributor can have a second neighbor, since the path has
no triangle. But no path vertex here has two leaf neighbors.

We first work on a subset $Y$ in which each deletion lowers $m=m(Y)$
by one. We call such a set critical. Assume it contains a lit triple.
A row cannot contain both $b$ and $a$, since the second component of
any light serving $b$ can be replaced to serve both without loss.
This would make the $a$ entry of the row redundant. Likewise
$d$ excludes $c$. Each light using an outer label $b$ or $d$ serves
at most two entries. A light using only inner labels serves at most
four, with at most two per row.

Up to reversing the path, the lit triple has the form
\[
 A=(x,a),\qquad C=(x,c),\qquad I=(y,a),\qquad x\ne y.
\]
After each of two deletions partition the remaining entries among
$m-1$ lights, assigning each entry to just one light. We have
\begin{equation}\label{N-partitions}
\begin{array}{c|ccc}
 \text{deleted entry}&\multicolumn{3}{c}{\text{classes}}\\\hline
 C& AB & DJ & \cdots\\
 A& CD & BF & \cdots
\end{array}
\end{equation}
where juxtaposition denotes a class. Indeed after deleting $C$ the
class containing $A$ must contain an entry $B=(w,b)$, since otherwise
one could restore $C$ using a second light component serving $a,c$.
Likewise after deleting $A$ we need $D=(z,d)$ with $C$.
Now $D$ cannot be alone in the first partition, since it could take
$C$ back. Similarly $B$ needs a partner in the second.
Thus $J$ has label $c$ or $d$ and $F$ has label $a$ or $b$.
The displayed pairs are entire classes. The six entries
$A,C,I,B,D,J$ are distinct, while $F$ may equal $I$.

Writing $n=\card Y$, we have
\[
 4\le m\le n-3 .
\]
Indeed $I$ needs a third class after deletion of $C$, and
$ACI,DJ,B$ cover six entries. In particular $n\ge7$.
For $m=4$ there is precisely one further class in each partition,
of size $n-5$. Thus $n\le9$. Equality would require each last class
to use two entries of each inner label. But the last class of the first partition
becomes that of the second by replacing $F$ by $J$, which changes the count
in $\{a,b\}$. Thus $n\le8$ when $m=4$.

\begin{proof}[Completion of Theorem~\ref{N-sharp}]
For an obstruction take a smallest subset preserving $m$. It is
critical and still contains a lit triple. This gives the bound seven.
Suppose the compatibility graph of $X$ is triangle-free. Rows $w$ and $y$ are distinct
by the exclusion of $a,b$ in a row and both are neighbors of $x$.
They are therefore incompatible. In particular $F\ne I$.
The classes $ACI,BF,DJ$ cover seven distinct entries, so $n\ge8$.
At eight entries we have $m=4$. With $G$ the eighth entry, the final
classes of \eqref{N-partitions} are $IFG$ and $IJG$. They must each
use both inner labels. Hence $F$ has label $a$ and $J,G$ have label
$c$. The latter two are in different rows and one has row $y$ by
the two-row limit on $IJG$. Now $z\ne y$ by exclusion of $c,d$ in
one row. Thus $z,y$ are incompatible as distinct neighbors of $x$.
Since $J$ shares a light with $D$, it follows that $G=(y,c)$.
But $ACIG$ is then lit and $BF,DJ$ cover the rest, a contradiction.
This proves the bound nine.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{N-comparison}]
In the path case take a smallest subset preserving the light count,
starting with the vertices of the hull. If this subset is pairwise
antipodal, apply Lemma~\ref{N-reduction}. Otherwise consider its
compatibility components separately. The light counts add and so
do the envelopes by disjointness of open translates across components.
Each component is critical, and the size or light-count hypothesis
passes to it. On components without a lit triple use
Lemma~\ref{N-reduction}. Each nonsingleton component contains a
compatible pair and is in convex position, so a positive gain on any
one such component suffices.

Use the notation of \eqref{N-partitions} for a component with a lit
triple, now denoting this component by $Y$. We first exclude
$n=8$, $m=5$. Four disjoint lit pairs are impossible, as are disjoint
lit classes of sizes $3,2,2$, since the last entry could be served
separately. Thus $F=I$ by $ACI,BF,DJ$. Write $G,H$ for the remaining
entries. $GH$ is impossible by $ACI,DJ,GH$. In the first partition
one of $G,H$ must share a light with $I$, and in the second one
must share a light with $J$. They must be the same entry, say $G$,
since otherwise these pairs with $AB,CD$ give four disjoint pairs.
Now $H$ has no neighbor among $I,J,G$. Neither $HA$ nor $HC$ is
possible, by $HA,BI,CD,JG$ or $HC,AB,DJ,IG$. Finally $HB,ACI,DJ$
and $HD,ACI,JG$ exclude $B,D$ as neighbors of $H$.
This contradicts connectedness.

Thus under either hypothesis $m=4$ and $n$ is seven or eight.
We exhibit three pairwise antipodal entries avoiding a column
with at least two entries. Since each column is exposed by a
functional of the second coordinate, Theorem~\ref{N-inc} will give
the desired uniform gain.

\emph{Seven entries.} We have $F=I$, since otherwise $ACI,BF,DJ$
suffice. Write $G$ for the remaining entry. Both $IG$ and $JG$
are lit pairs, so $G$ has label $a$ or $c$. For label $a$, the
pair $BG$ is impossible by $ACI,BG,DJ$. Thus $B,D,G$ are pairwise
antipodal and avoid the $c$ column containing $C,J$.
For label $c$, the pair $CG$ is impossible since then $ACG$ would
be lit, leaving $BI,DJ$. Thus $B,C,G$ are pairwise antipodal,
avoiding the $a$ column containing $A,I$.

\emph{Eight entries with $F=I$.} Write $G,H$ for the two others.
The lit triples $IGH,JGH$ force $J$ to have label $c$ and $G,H$
to have labels $a,c$ respectively after renaming. If $G,H$ use
different rows then $I,J$ must also be in those rows. Thus $IGHJ$
is a lit rectangle, leaving $AB,CD$. If $G,H$ use the same row and
$CH$ is compatible then $ACGH,BI,DJ$ suffice. Both are impossible.
Hence $B,C,H$ are pairwise antipodal and avoid the $a$ column.

\emph{Eight entries with $F\ne I$.} The last classes are $IFG$
and $IJG$ with $G$ the eighth entry. As before $F$ has label $a$,
$J,G$ have label $c$, and one of $J,G$ has row $y$. If it is $G$
then $ACIG,BF,DJ$ suffice. Thus $J$ has row $y$. Now $DG$ is
impossible by $ACIJ,BF,DG$. Hence $B,D,G$ are pairwise antipodal
and avoid the $a$ column. This completes all cases.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}